\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Proper plexes in Latin squares and Steiner triple systems},pdfauthor={Emma Vine},
  pdfsubject={Latin squares and combinatorial designs},
  pdfkeywords={Latin square, plex, Steiner triple system, zero-sum flow, local limit theorem}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{section}{Section}{Sections}
\Crefname{section}{Section}{Sections}
\crefname{equation}{}{}
\Crefname{equation}{}{}
\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\load}{load}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\bOne}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cS}{\mathcal S}
\newcommand{\cH}{\mathcal H}
\newcommand{\cC}{\mathcal C}
\newcommand{\cW}{\mathcal W}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cU}{\mathcal U}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cI}{\mathcal I}
\newcommand{\cL}{\mathcal L}
\newcommand{\cK}{\mathcal K}
\newcommand{\cR}{\mathcal R}
\newcommand{\sO}{\mathcal S^{\circ}}
\newcommand{\Omo}{\Omega^{\circ}}
\newcommand{\bv}{\mathbf v}
\newcommand{\hp}{\widehat p}
\newcommand{\Vbig}{V_{\mathrm{big}}}
\newcommand{\Vmid}{V_{\mathrm{mid}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]

\newcommand{\leanabstract}{The existence, counting and sharpness statements have been verified in Lean~4.}

\newcommand{\leansection}{%
\newpage
\section*{Formal verification}
We used Lean 4.36.0 and Mathlib v4.36.0. All names below are in \texttt{ProperPlex}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Declaration & Scope \\
\midrule
\Cref{thm:one} & \texttt{dense\_plexes} & Individual plexes \\
\Cref{cor:pula} & \texttt{proper\_plexes} & Two complementary proper plexes \\
\Cref{thm:partition} & \texttt{ordered\_partitions} & Ordered partitions \\
\Cref{cor:flow} & \texttt{zero\_sum\_flows} & Zero-sum $3$-flows \\
\bottomrule
\end{tabular}
\end{center}
The formal definitions require bijections in each row and column of a
square, and exactly one triple per pair of distinct points in a Steiner
triple system. The counts are of subsets or of colourings, with parts
labelled even for equal degrees. The thresholds are uniform in the object
and the degrees. The flow count distinguishes all assignments to the blocks.

The statements \texttt{dense\_rate} and \texttt{ordered\_rate} give
both bounds in \eqref{eq:rate}. For Latin squares, \texttt{cyclic\_no\_odd}
excludes odd degrees in the cyclic square of even order, which gives
\texttt{latin\_obstruction}. For a Steiner triple system,
\texttt{steiner\_obstruction} proves $3|S|=kn$ and hence $3\mid kn$
for every $k$-plex $S$.

\emph{Choosing the probabilities.}
Both proofs adapt the probabilities to the phases of low energy.
The formal proof makes the correction on a finite grid. Here is the
observation behind \texttt{Transfer.finite\_transfer}.
In a finite abelian group $D$ consider nested sets $B_0,B_1,\ldots$
containing zero with $B_i-B_j\subseteq B_{i+j}$. Since $0\in B_0$,
each $B_j$ is symmetric and $B_i+B_j\subseteq B_{i+j}$. Let $u\in D$ and
assume that each character $\chi$ with $\chi(u)\ne1$ has
$\Real\chi(t)\le0$ for some $t\in B_1$.
If $L$ is a positive integer with $|D|<2^L$, then $u\in B_{8L^2}$.

Indeed, some $i<4L$ has $|B_{i+1}|\le5|B_i|/4$, since $(5/4)^4>2$.
Put $A=B_i$ and $f(\chi)=\sum_{x\in A}\chi(x)$. Both $A$ and $A+t$
are contained in $B_{i+1}$. Thus for $\chi(u)\ne1$ the corresponding
$t$ gives
\[
 |f(\chi)|\le |1-\chi(t)|\,|f(\chi)|
 \le |A\mathbin{\triangle}(A+t)|\le |A|/2 .
\]
By orthogonality $\sum_\chi |f(\chi)|^{2L}\Real\chi(-u)$ is $|D|$
times the number of ways to write $u$ as a difference of two
sums of $L$ elements of $A$, with order and repetitions allowed.
The trivial character contributes $|A|^{2L}$, and the characters
with $\chi(u)\ne1$ contribute in absolute value at most
$|D|(|A|/2)^{2L}<|A|^{2L}$. All other terms are nonnegative.
Hence $u\in B_{2Li}\subseteq B_{8L^2}$. The formal proof applies this
argument to simultaneous shifts of the phase evaluations that preserve
all star sums.

\emph{Counting on a grid.}
For the final inversion the formal proof uses phases on the grid
$\frac{2\pi}{M}\Z$ modulo $2\pi$, where $M=3n^{100}$. Since $M>\rho$,
congruence of the degrees to their targets already implies equality.
This gives a finite sum with no discretisation error.

In the central box, the formal proof weights grid points by the
modulus of the integrand and normalises these weights to sum to one.
For the cubic phase $F$ it studies $T(t)=\E e^{\ii t F}$.
Summation by parts using small translations on the grid gives
$T'(t)+a tT(t)=o(1)$ uniformly for $0\le t\le1$, with $a$ real, bounded and
independent of $t$. Since $T(0)=1$, multiplication by $e^{a t^2/2}$ bounds
$\Real T(1)$ away from zero. The quadratic perturbation from shifting
the box has second moment $o(1)$. Separate estimates control the
contribution outside the boxes.

The proofs use only the standard axioms of Lean. The lattice transference
theorem and the Gaussian estimates above are outside the formalization.
}

\begin{document}
\title[Proper plexes in Latin squares and Steiner triple systems]%
{Proper plexes in Latin squares\\and Steiner triple systems}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{January 1, 2027}
\begin{abstract}
A $k$-plex meets each row, column and symbol of a Latin square
exactly $k$ times. Egan and Wanless asked whether every Latin square of order $n>2$ has one for some $0<k<n$.
Pula asked an equivalent question about partitions. We answer both
for all large $n$. Fix $0<\alpha<1/2$. Every sufficiently
large Latin square has a $k$-plex for every $k\in[\alpha n,(1-\alpha)n]$
if $n$ is odd and for every even $k$ in this interval if $n$ is even.
In every sufficiently large Steiner triple system, with $r=(n-1)/2$,
a set of blocks covering each point $k$ times exists for
$k\in[\alpha r,(1-\alpha)r]$ precisely when $3\mid kn$. We count
these sets up to a factor $e^{o(n^2)}$ and prove a partition theorem
for prescribed degrees. We also obtain a zero-sum $3$-flow in every
sufficiently large Steiner triple system. \leanabstract
\end{abstract}
\maketitle
\section{Introduction}

\subsection{The question and the main result}

A \emph{Latin square} of order $n$ is an $n\times n$ array filled with
$n$ symbols so that each symbol occurs once in each row and once in
each column. A \emph{$k$-plex} is a set of cells that meets each row,
each column and each symbol exactly $k$ times. A $1$-plex is a
transversal. The whole square is an $n$-plex, and a $k$-plex with
$0<k<n$ is called \emph{proper}. The complement of a $k$-plex is an
$(n-k)$-plex.

Egan and Wanless~\cite[after Theorem~4.3]{EWpart} asked whether
every Latin square of order $n>2$ contains a proper plex.
Pula~\cite[Section~3]{Pula} asked the equivalent question of whether
the square can be partitioned into proper plexes. Indeed, one such
plex and its complement suffice. At order $2$ there is no transversal.

A \emph{Steiner triple system} of order $n$ is a set of $n$ points
with a family of $3$-element subsets, called blocks, such that any two
points lie in exactly one block. Such systems exist exactly when
$n\equiv1$ or $3\pmod6$. Each point lies in $r=(n-1)/2$ blocks. By
analogy, a \emph{$k$-plex} of the system is a set of blocks containing each
point exactly $k$ times. It is also called a $k$-parallel class.

\begin{theorem}\label[theorem]{thm:one}
For every $\alpha\in(0,\frac12)$ there is $n_0(\alpha)$ such that the
following holds for $n\ge n_0(\alpha)$.
\begin{enumerate}
\item[(a)] If $n$ is odd, every Latin square of order $n$ has a
$k$-plex for every integer $k$ with $\alpha n\le k\le(1-\alpha)n$.
\item[(b)] If $n$ is even, every Latin square of order $n$ has a
$k$-plex for every even $k$ with $\alpha n\le k\le(1-\alpha)n$.
\item[(c)] Every Steiner triple system of order $n$ has a $k$-plex for
every integer $k$ with $\alpha r\le k\le(1-\alpha)r$ and $3\mid kn$.
\end{enumerate}
The number of these $k$-plexes is
$\exp\big((\Ent(\kappa,1-\kappa)+o(1))N\big)$. Here $N$ is the number
of cells or blocks, $\kappa=k/n$ or $k/r$ respectively, and
$\Ent(x_1,\dots,x_m)=-\sum_i x_i\log x_i$. The $o(1)$ tends to $0$ as
$n\to\infty$, for fixed $\alpha$, uniformly in $k$ and in the square or
the system.
\end{theorem}

In (c) the condition $3\mid kn$ says that $3\mid k$ if
$n\equiv1\pmod6$. It is void if $n\equiv3\pmod6$.

In this range the list of degrees guaranteed at each order is sharp. A $k$-plex of a Steiner triple
system has $kn/3$ blocks, so $3\mid kn$ is needed in every system. For even $n$
and odd $k$, the addition table of $\Z_n$ has no $k$-plex. Indeed, sum
the expression (row) $+$ (column) $-$ (symbol) over the cells of a
$k$-plex. Each term is $0$ in $\Z_n$, and the total is
$k\,n(n-1)/2\not\equiv0\pmod n$. This obstruction is classical, see
Wanless~\cite[Theorem~7]{Wanless}.

\newpage
\begin{corollary}\label[corollary]{cor:pula}
Every sufficiently large Latin square can be partitioned into two
proper plexes.
\end{corollary}

\begin{proof}
Take $\alpha=1/4$ and $k=2\lfloor n/4\rfloor$. For $n\ge8$ this even
integer lies between $n/4$ and $3n/4$. Apply \cref{thm:one} and take the
complement of the resulting plex.
\end{proof}

Rodney's conjecture asks for a $2$-plex, or duplex, in every Latin
square of order at least two. The stronger conjecture that there are
$\lfloor n/2\rfloor$ disjoint duplexes would give a $k$-plex for every
even $k\le n$, by taking unions. For the attribution to Rodney see
Egan and Wanless~\cite[Conjectures~1.1 and~1.2]{EWpart} and
Halasz~\cite[Conjecture~1.4]{Halasz}.
Wanless~\cite[Conjectures~2 and~3]{Wanless} formulated the disjoint
version and verified it up to order $8$. Egan and
Wanless~\cite[Theorem~4.3]{EWpart} reached order $9$.
\Cref{thm:one} gives every even degree in the stated interval for
$n\ge n_0(\alpha)$. The case $k=2$ remains open.

\Cref{thm:one} is a special case of a result on partitions. Let us call
an integer $k$ \emph{admissible} if one of the following holds.
\begin{itemize}
\item We consider Latin squares of odd order.
\item We consider Latin squares of even order, and $k$ is even.
\item We consider Steiner triple systems of order $n$, and $3\mid kn$.
\end{itemize}

\begin{theorem}\label[theorem]{thm:partition}
For every $\alpha>0$ and $m\ge2$ there is $n_0(\alpha,m)$ such that
the following holds for every Latin square of order
$n\ge n_0(\alpha,m)$, with $\rho=n$, and every Steiner triple system of
order $n\ge n_0(\alpha,m)$, with $\rho=(n-1)/2$. Let
$k_1,\dots,k_m\ge\alpha\rho$ be admissible integers with
$k_1+\dots+k_m=\rho$ and
\begin{equation}\label{eq:largepart}
\max_i k_i\ge\Big(\frac13+\alpha\Big)\rho .
\end{equation}
Then the cells (or blocks) can be partitioned into a $k_1$-plex, a
$k_2$-plex, \dots, and a $k_m$-plex. The number of such ordered
partitions is
$\exp\big((\Ent(\frac{k_1}\rho,\dots,\frac{k_m}\rho)+o(1))N\big)$, where
$N$ is the number of cells or blocks and the $o(1)$ is uniform for
fixed $\alpha,m$.
\end{theorem}

\begin{proof}[Proof of \cref{thm:one} from \cref{thm:partition}]
Let $\alpha'=\min(\alpha,\frac17)$. Apply \cref{thm:partition} with
$m=2$, with $\alpha'$ for $\alpha$, and with parts $k$ and $\rho-k$.
The number $\rho$ is admissible for Latin squares by parity, and for
Steiner triple systems since $\rho n$ is three times the block count.
So $\rho-k$ is admissible when $k$ is. The larger part is at least
$\frac\rho2\ge(\frac13+\alpha')\rho$. An ordered partition into a
$k$-plex and a $(\rho-k)$-plex is the same thing as a $k$-plex.
\end{proof}

For instance, every large Latin square of odd order splits into an
$\frac{n-1}2$-plex and an $\frac{n+1}2$-plex. The condition
\eqref{eq:largepart} comes from our method. We know no example showing that it is
needed.

\subsection{Zero-sum flows}

A \emph{zero-sum $3$-flow} on a Steiner triple system assigns a
weight in $\{-2,-1,1,2\}$ to each block so that the weights on the
blocks through each point sum to zero. Akbari, Khosrovshahi and
Mofidi~\cite{AKM} conjectured that every system of order greater
than $7$ has such a flow. We take the statement and attribution from
\cite{ABDM} and \cite[Conjecture~1.3, preprint]{AMPW}, as we have
not consulted~\cite{AKM} directly. Akbari, Burgess, Danziger and
Mendelsohn~\cite{ABDM} constructed a system with such a flow at each
order $n>7$ with $n\equiv1$ or $3\pmod6$. Here is a consequence of \cref{thm:one}(c) for arbitrary systems.

\begin{corollary}\label[corollary]{cor:flow}
Every Steiner triple system of sufficiently large order has a
zero-sum $3$-flow. If there are $b$ blocks, the number of such
flows is $\exp((\log 4+o(1))b)$, uniformly in the system.
\end{corollary}

\begin{proof}
Put $s=3\lfloor(r+3)/6\rfloor$ and $a=2r-3s$. Then $|2s-r|\le3$
and $|2a-r|\le9$. Both $sn$ and $an$ are multiples of $3$, since
$3\mid s$ and $rn=3b$. For $r\ge18$ both degrees lie in $[r/4,3r/4]$.

Choose an $a$-plex $P$ and an $s$-plex $Q$, allowing any intersection.
Give block $e$ the weight
\[
  \bOne_P(e)+3\bOne_Q(e)-2 .
\]
The sum at each point is $a+3s-2r=0$. The four pairs of indicators
give the four distinct weights $-2,-1,1,2$, so the flow determines
the ordered pair $(P,Q)$, even if $a=s$. Both $a/r$ and $s/r$ tend to
$1/2$. By \cref{thm:one}(c) and continuity of entropy, each choice
can be made in $\exp((\log 2+o(1))b)$ ways. Multiplying gives the
lower bound. There are only $4^b$ assignments of weights.
\end{proof}

\subsection{Examples}

\begin{example}
Consider the addition table of $\Z_n$. For $j\in\Z_n$ let $T_j$ be the
set of cells $(x,x+j)$. It meets each row and each column once, and
the symbol in $(x,x+j)$ is $2x+j$. If $n$ is odd, $T_j$ is a
transversal, and the union of $k$ of these sets is a $k$-plex. If $n$ is
even, $T_j$ contains each symbol of the parity of $j$ twice and no
other symbol. So $T_0\cup T_1$ is a $2$-plex, and unions of such pairs
give $k$-plexes for all even $k$. Here is $T_0\cup T_1$ for $n=4$.
\[
\begin{array}{cccc}
\boxed{0}&\boxed{1}&2&3\\
1&\boxed{2}&\boxed{3}&0\\
2&3&\boxed{0}&\boxed{1}\\
\boxed{3}&0&1&\boxed{2}
\end{array}
\]
\end{example}

\begin{example}
For $n=7$ we have $r=3$, and $3\mid 7k$ leaves only $k=0$ and $k=3$. The
Fano plane has no proper plex. For $n=13$ we have $r=6$, and the only
proper value is $k=3$. The translates modulo $13$ of $\{0,1,4\}$ and of $\{0,2,7\}$
form a Steiner triple system, because the differences
$\pm1,\pm3,\pm4,\pm2,\pm5,\pm6$ are all distinct. The $13$
translates of either block form a $3$-plex.
\end{example}

\subsection{What was known}

\emph{Almost all squares.} Bowtell and
Montgomery~\cite[Theorem~1.1]{BM} proved that almost every Latin square
has a decomposition into transversals. Such a square has a
$k$-plex for every $0\le k\le n$. Hou and Zhang~\cite[Corollaries~1.2 and~1.4]{HZ}
counted these decompositions. They proved the analogous results for
almost all Steiner triple systems of order $n\equiv3\pmod6$. Resolvability
of these systems was also proved by Bao, Chen and
Fan~\cite[Corollary~1]{BCF}.

Here is how the count for a typical object follows. Write $\rho=n$ or
$r$ as appropriate. By~\cite{HZ} the logarithm of the number of
resolutions is $N(\log\rho-3+o(1))$. Group $k$ classes together.
For a fixed $k$-plex the multiplicity of this construction is at most
the product of the numbers of resolutions of the plex and its complement.
Each side of degree $b\in\{k,\rho-k\}$ has codegrees at most one,
so the entropy bound of Dai, Divoux and Kelly~\cite[Theorem~1.3]{DDK}
bounds its log count, when positive, by
$(bN/\rho)(\log b-3+o(1))$. Subtracting both estimates gives the lower
bound in \cref{thm:one}. The upper bound follows by counting subsets of
size $kN/\rho$. Our result applies to \emph{every} sufficiently large
square and to both admissible residue classes of orders for Steiner triple systems.

\emph{Group tables.} The table of a finite group of order $n$ has a
$k$-plex for every even $k\le n$. This follows from
Wanless~\cite[Theorems~4 and~7]{Wanless} and the Hall--Paige theorem
(see Eberhard, Manners and Mrazovi\'c~\cite{EMM}).
Kline~\cite[Theorem~1]{Kline} counts simple difference matrices.
For three rows a normalised column $(x,y^{-1},1)$ records the three
quotients $xy,x,y^{-1}$, so a set of such columns of index $k$
corresponds to a $k$-plex. For sufficiently large groups and $0<k<n$,
the count is positive precisely when $k$ is even or the Sylow
$2$-subgroups are trivial or noncyclic. In those cases Kline determines
its logarithm with error $o(n\min(k,n-k))$, uniformly in $k$.

\emph{All squares, weaker conclusions.} Alon, Haxell, Milojevi\'c and
Verstra\"ete~\cite[Theorem~1.3]{AHMV} proved that a $\rho$-regular
$3$-uniform hypergraph has, for each $1\le k\le\rho$, a spanning
subhypergraph with all degrees in $\{k,k+1,k+2\}$. This applies to
all Latin squares and all Steiner triple systems and does not guarantee
equal degrees. Halasz~\cite[Theorems~4.3(b) and~4.19]{Halasz} finds in Latin
squares sets that meet every row and column exactly $k$ times and
every symbol at most $k+1$ times, for fixed $k$ and large $n$, or
at most $4k$ times, for every $k\le n$.

\emph{Restrictions.} Egan and Wanless~\cite{EW} constructed for every
even $n>2$ a Latin square with no $k$-plex for odd
$k<\lfloor n/4\rfloor$. Bryant and Horsley~\cite{BH} constructed
Steiner triple systems without a $1$-plex for infinitely many orders
$n\equiv3\pmod6$. The existence of a system of order at least $7$
without a $3$-plex was listed as open by Colbourn et
al.~\cite[Section~2.7]{STS19}.

\subsection{Idea of the proof}\label{sec:idea}

Give each cell a random colour, independently, so that each letter
(row, column or symbol) expects the right number of cells of each colour.
We must show that all these numbers are correct with positive
probability. Kuperberg, Lovett and Peled~\cite{KLP} used this strategy for
designs and other regular structures with a large symmetry group. An
arbitrary Latin square need not have a transitive group of symmetries.
This is the main difficulty.

For simplicity take two colours, and let $p_e$ be the probability that
the cell $e$ is chosen for the $k$-plex. By Fourier inversion, the
probability is an average over all phases
$\theta=(\theta_v)$, one phase for each letter $v$, of
\[
 \prod_e\big(1-p_e+p_e e^{\ii\theta_e}\big)\,
 e^{-\ii k\sum_v\theta_v},\qquad \theta_e=\sum_{v\in e}\theta_v .
\]
The product is small unless almost all $\theta_e$ are close to
$2\pi\Z$. One such region is around $\theta=0$, and it gives a positive
contribution. But there can be others. In the table of $\Z_n$, put
$\theta=\frac{2\pi x}n$ on row $x$, $\frac{2\pi y}n$ on column $y$
and $-\frac{2\pi z}n$ on symbol $z$. Then $\theta_e\in2\pi\Z$ for all $e$. The
product is $1$, and the last factor is
$e^{-\ii k\pi(n-1)}$. It equals $1$ if $k$ is admissible, and $-1$ otherwise.
In a square that is only close to such a table, there are regions
where the $\theta_e$ are small but not zero, and the phase must be
controlled exactly.

We do this by adapting the probabilities $p_e$ to the square. The
starting point is Pula's integral weight. For any cell $f$ there is an
integer-valued function on the cells, supported near $f$, whose sums around
all letters are equal to $2$. We arrange for the evaluations of $p$ on certain
phase vectors to agree, up to a small error, with the evaluations
of an integral weight, with a correction for the remainder of $k$
modulo $2$ (modulo $3$ in a Steiner triple system).
The individual coordinates of the weight can be large.
We need only $O(\log n)$ directions to represent the phases of
energy $E_X\le T=(\log n)^4$, up to a small displacement and the
natural symmetries of the integral. The larger region
$E_X\le K_0n\log n$ breaks into at most $e^{O(\log^2 n)}$ classes.
The extra classes are handled by upper bounds.

For odd $k$ in a square of odd order, and for $3\nmid k$ in a Steiner
triple system, an arithmetic lemma (\cref{sec:arith}) gives the missing
divisibility for approximate solutions. A transference theorem of
H{\aa}stad~\cite{Hastad} then gives a small correction to $p$.
Once the phases are right, all main contributions have a positive real part.

\subsection{Limits}

The number $n_0$ is not computed. The theorems say nothing when
$k=o(n)$. In particular they do not address Rodney's conjecture
($k=2$ for Latin squares) or $k=3$ for Steiner triple systems. For
even $n$ and odd $k$ the answer depends on the square, and we give no
criterion.

\subsection{Plan}

\Cref{sec:setup} sets up a common language for the two structures.
\Cref{sec:arith} proves the arithmetic lemma. \Cref{sec:prob} chooses
the probabilities. \Cref{sec:gauss,sec:classes} contain the analysis, and
\cref{sec:end} completes the proof of \cref{thm:partition}. There is one
proof for both structures, except in \cref{sec:arith}, where they need
different arguments.

\section{Common setting}\label{sec:setup}

\subsection{Letters and cells}\label{sec:common}

Let $\cS$ be a Latin square or a Steiner triple system of order $n$. In
both cases we have a set $V$ of \emph{letters}, and we regard $\cS$ as a
set of $3$-element subsets of $V$, called \emph{cells}.
\begin{itemize}
\item For a Latin square, $V=V_1\cup V_2\cup V_3$, where $V_1$ is the set
of rows, $V_2$ the set of columns and $V_3$ the set of symbols. These
sets have size $n$ and are taken to be disjoint. A cell is
$\{v_1,v_2,v_3\}$, where $v_3$ is the symbol in row $v_1$ and column
$v_2$. We call $1,2,3$ the \emph{types}.
\item For a Steiner triple system, $V$ is the set of $n$ points and the cells
are the blocks.
\end{itemize}
The \emph{star} of a letter $v$ is the set of cells containing $v$. A
$k$-plex is a set of cells that contains exactly $k$ cells of each
star. We use the following numbers.
\begin{center}
\begin{tabular}{lccccc}
\toprule
&$|V|$&$\rho$&$q$&$w$&$|\cS|$\\
\midrule
Latin square&$3n$&$n$&$n$&$2$&$n^2$\\
Steiner triple system&$n$&$\frac{n-1}2$&$\frac{n-3}2$&$3$&
$\frac{n(n-1)}6$\\
\bottomrule
\end{tabular}
\end{center}
Each star has $\rho$ cells, so $|\cS|=\rho|V|/3$. Two distinct letters
lie in at most one common cell. The numbers $q$ and $w$ appear in the
next lemma. For Latin squares the function $\Phi_f$ is due to
Pula~\cite[Theorem~3]{Pula}.

\begin{lemma}\label[lemma]{lem:weight}
For cells $e,f$ let $\Phi_f(e)=|e\cap f|$ if $e\ne f$, and
$\Phi_f(f)=3-q$. Then $\Phi_f(e)=\Phi_e(f)$, and for all cells $f$ and letters $v$
\begin{equation}\label{eq:weight}
 \sum_{e\ni v}\Phi_f(e)=w .
\end{equation}
Moreover $\sum_f|\Phi_f(e)|\le4n$ for every cell $e$, if $n\ge9$.
\end{lemma}
\begin{proof}
The symmetry is clear. Let $v\notin f$. In a Latin square, $v$
lies in exactly one common cell with each of the two letters of $f$ of the
other types. In a Steiner triple system it lies in exactly one
common block with each of the three points of $f$. So the sum is $w$. If $v\in f$,
each of the $\rho-1$ cells $e\ne f$ containing $v$ satisfies
$|e\cap f|=1$. The sum is $\rho-1+3-q$, which is $2$ for Latin squares
and $3$ for Steiner triple systems. Finally, $3(\rho-1)$ cells $f\neq e$ meet
$e$, each in one letter, so the last sum is $3(\rho-1)+(q-3)\le4n$.
\end{proof}

\subsection{Phases, energy and gauges}

Let $\T=\R/2\pi\Z$, and for $x\in\T$ or $x\in\R$ let $\norm x$ be the
distance from $x$ to $2\pi\Z$. A \emph{phase} is an element
$\theta=(\theta_v)_{v\in V}$ of $\T^V$. For a phase, or for a real
vector indexed by $V$, and for a cell $e$, we write
\[
 \theta_e=\sum_{v\in e}\theta_v .
\]
The \emph{energy} of $\theta$ is $E(\theta)=\sum_{e\in\cS}\norm{\theta_e}^2$.
By the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:energysum}
 E(\theta^1+\dots+\theta^j)\le j\sum_{i=1}^jE(\theta^i).
\end{equation}

A \emph{gauge} is a phase $\gamma$ of the following form. For a Latin
square, $\gamma$ is constant on each type, and the three constants have
sum $0$. For a Steiner triple system, $\gamma$ is constant and
$3\gamma=0$. The gauges form a group $\Gamma$, and $\gamma_e=0$ for all
$\gamma\in\Gamma$ and $e\in\cS$. If $k$ is admissible, then
\begin{equation}\label{eq:gaugesum}
 k\sum_{v\in V}\gamma_v=0\qquad(\gamma\in\Gamma).
\end{equation}
Indeed, the sum is already $0$ for Latin squares. For Steiner triple systems
the left side is $\frac{kn}3\cdot3\gamma=0$, because $3\mid kn$.

Let $M(\theta)$ denote any of the \emph{means} of $\theta$. For a Steiner triple
system there is one mean,
$M(\theta)=\frac1n\sum_{v\in V}e^{\ii\theta_v}$. For a Latin square
there are three, $M_i(\theta)=\frac1n\sum_{v\in V_i}e^{\ii\theta_v}$.
We use the inequalities $\frac2\pi\norm x\le|e^{\ii x}-1|\le\norm x$.

\begin{lemma}[Close or far]\label[lemma]{lem:closefar}
There are absolute constants $\eps_0>0$, $C_1$ and $n_1$ such that the
following holds for $n\ge n_1$. If $E(\theta)\le\eps_0n^2$, then exactly
one of the following is true.
\begin{itemize}
\item \emph{$\theta$ is close to $0$:} there is a gauge $\gamma$ with
$\sum_{v}\norm{\theta_v-\gamma_v}^2\le C_1E(\theta)/n$.
\item \emph{$\theta$ is far from $0$:} every mean satisfies
$|M(\theta)|^2\le C_1(E(\theta)+1)/n^2$.
\end{itemize}
\end{lemma}
\begin{proof}
If $\theta$ is close to $0$, then for some gauge $\gamma$ the average of
$\norm{\theta_v-\gamma_v}^2$ over any type is at most $C_1\eps_0$. So
all $|M(\theta)|$ are close to $1$ when $\eps_0$ is small, and
$\theta$ is not far from $0$. It remains to show that one of the
alternatives holds. Put $z_v=e^{\ii\theta_v}$.

\emph{Latin squares.} Write $M_i=M_i(\theta)$ and
$\eps=E(\theta)/n^2$. For a column $v$, the
number $z_vM_3-\overline{M_1}$ is the average, over the cells
$e=\{v_1,v,v_3\}$ in the star of $v$, of
$z_vz_{v_3}-\overline{z_{v_1}}=\overline{z_{v_1}}(e^{\ii\theta_e}-1)$. Hence
\begin{equation}\label{eq:colavg}
 \sum_{v\in V_2}|z_vM_3-\overline{M_1}|^2\le\frac1nE(\theta)=\eps n.
\end{equation}
The left side equals
$n(|M_3|^2+|M_1|^2-2\Real(M_1M_2M_3))\ge n|M_3|^2(1-|M_2|^2)$. By symmetry,
$|M_i|^2(1-|M_j|^2)\le\eps$ whenever $i\ne j$. If $|M_i|^2<\frac12$
for all $i$, then $|M_i|^2\le2\eps$ for all $i$, and $\theta$ is far
from $0$. Otherwise some $|M_i|^2\ge\frac12$. Then
$1-|M_j|^2\le2\eps$ for the two other types $j$, so $|M_j|^2\ge\frac12$, and then
$1-|M_i|^2\le2\eps$ as well. Let $\beta_i$ be the argument of $M_i$. Then
\[
 \sum_{v\in V_i}|z_v-e^{\ii\beta_i}|^2=2n(1-|M_i|)\le4\eps n .
\]
The mean over $v\in V_2$ of $z_vM_3-\overline{M_1}$ is
$M_2M_3-\overline{M_1}$. So \eqref{eq:colavg} gives
$|M_2M_3-\overline{M_1}|^2\le\eps$, and hence
$\norm{\beta_1+\beta_2+\beta_3}\le C\sqrt\eps$. The gauge equal to
$\beta_1$, $\beta_2$ and $-\beta_1-\beta_2$ on the three types then shows that
$\theta$ is close to $0$.

\emph{Steiner triple systems.} Write $M=M(\theta)$. Let $v\in V$. For a
block $e=\{v,v',v''\}$ we have
$z_vz_{v'}-\overline{z_{v''}}=\overline{z_{v''}}(e^{\ii\theta_e}-1)$.
Summing over all $v'\neq v$ we get
\[
 \big|z_v(nM-z_v)-(n\overline M-\overline{z_v})\big|
 \le2\sum_{e\ni v}\norm{\theta_e}.
\]
So $n|z_vM-\overline M|\le2+2\sum_{e\ni v}\norm{\theta_e}$, and
\begin{equation}\label{eq:pointavg}
 \sum_v|z_vM-\overline M|^2\le\frac8{n}+\frac{8\rho}{n^2}\cdot3E(\theta)
 \le\frac{12(E(\theta)+1)}n .
\end{equation}
Let $\eps=12(E(\theta)+1)/n^2$. The left side of \eqref{eq:pointavg}
is $n(2|M|^2-2\Real M^3)$, and
\[
 2|M|^2-2\Real M^3\ge2|M|^2(1-|M|)\ge|M|^2(1-|M|^2).
\]
Hence $|M|^2(1-|M|^2)\le\eps$. If $|M|^2\le\frac12$, then
$|M|^2\le2\eps$ and $\theta$ is far from $0$. Otherwise
$1-|M|^2\le2\eps$. Let $\beta$ be the argument of $M$. As before
$\sum_v|z_v-e^{\ii\beta}|^2\le4\eps n$. Averaging
$z_vM-\overline M$ over $v$ and using \eqref{eq:pointavg}, we get
$|M^2-\overline M|^2\le\eps$, so $\norm{3\beta}\le C\sqrt\eps$. Thus there is a gauge
$\gamma$ with
\begin{equation}\label{eq:plusone}
 \sum_v\norm{\theta_v-\gamma}^2\le C\eps n\le\frac{C'(E(\theta)+1)}n .
\end{equation}
We must remove the term $1$. Let
$\xi_v\in(-\pi,\pi]$ represent $\theta_v-\gamma$. Suppose first that
$|\xi_v|\le1$ for all $v$. Then $|\xi_e|\le3<\pi$ and
\[
 E(\theta)=\sum_e\xi_e^2=\rho\sum_v\xi_v^2+\sum_{v\ne v'}\xi_v\xi_{v'}
 =q\sum_v\xi_v^2+\Big(\sum_v\xi_v\Big)^2\ge q\sum_v\xi_v^2 ,
\]
so $\theta$ is close to $0$. Suppose now that $|\xi_v|>1$ for some
$v$. By \eqref{eq:plusone}, at most $n/16$ points $v'$ have
$|\xi_{v'}|>\frac14$, if $\eps_0$ is small and $n$ is large. So at least
$\rho-\frac n{16}\ge\frac\rho2$ blocks $e\ni v$ have two other points with
$|\xi_{v'}|\le\frac14$. They satisfy $\frac12\le|\xi_e|\le\pi+\frac12$ and
$\norm{\theta_e}\ge\frac12$. Hence $E(\theta)\ge\frac\rho8\ge1$ for large $n$, and
the term $1$ in \eqref{eq:plusone} is absorbed.
\end{proof}

We say that $\theta,\theta'$ are \emph{close} if $\theta-\theta'$ is
close to $0$, and \emph{far} if it is far from $0$. There is an
absolute constant $\eps_1>0$ such that closeness is an equivalence
relation on $\{E(\theta)\le\eps_1n^2\}$. Indeed, if $\theta-\theta'$ and
$\theta'-\theta''$ are close to $0$, then $\theta-\theta''$ has all
its means close to $1$ in modulus. So it is not far from $0$, and by
\cref{lem:closefar} it is close to $0$.

\begin{lemma}[Packing]\label[lemma]{lem:packing}
Let $\theta^1,\dots,\theta^N$ be pairwise far, with $E(\theta^i)\le E_0$ for all $i$.
\begin{enumerate}
\item[(i)] There is an absolute constant $c_0>0$ such that $E_0\le c_0n$ implies
$N\le2n$ for large $n$.
\item[(ii)] For every $K\ge1$ there is $C_K$ such that $E_0\le Kn\log n$ implies
$N\le\exp(C_K\log^2n)$ for large $n$.
\end{enumerate}
\end{lemma}
\begin{proof}
For a Latin square let $V_0=V_1$ be the set of rows. For a Steiner
triple system let $V_0=V$. The unit vectors
$u_i=n^{-1/2}(e^{\ii\theta^i_v})_{v\in V_0}$ in $\C^n$ satisfy
$|\ip{u_i}{u_j}|^2=|M(\theta^i-\theta^j)|^2\le\tau$ for $i\ne j$, with
$\tau=C_1(4E_0+1)/n^2$, by \eqref{eq:energysum}. We use the inequality
$\rank G\ge(\tr G)^2/\sum_{i,j}|G_{ij}|^2$ for positive semidefinite matrices $G$.

(i) Suppose $N\ge2n+1$, and keep $2n+1$ of the vectors. Their Gram
matrix has rank at most $n$ and at least $(2n+1)/(1+(2n+1)\tau)$. If
$c_0$ is small and $n$ is large then $(2n+1)\tau<1$, and we have a contradiction.

(ii) Here $\tau\le\tau_1:=C\log n/n$ with $C$ depending on $K$. Let
$j=\lceil C'\log n\rceil$ with $C'$ chosen below. Suppose
$N\ge\tau_1^{-j}$, and keep $\lceil\tau_1^{-j}\rceil$ of the vectors.
Consider the matrix with entries $\ip{u_i}{u_{i'}}^j$. It is the Gram
matrix of the symmetric tensors $u_i^{\otimes j}$, so its rank is at
most $\binom{n+j-1}j\le(e(n+j)/j)^j$. Its diagonal entries are $1$ and
the others have squared modulus at most $\tau_1^j$. So its rank is at
least $\tau_1^{-j}/(1+2)$. This gives
$\frac13\le(e(n+j)\tau_1/j)^j\le(2eC\log n/j)^j$. For $C'=4eC$ the
right side is at most $2^{-j}<\frac13$, a contradiction. Hence
$N<\tau_1^{-j}\le n^j$.
\end{proof}

\subsection{Reserved letters}

For a set $X\subset V$ let $R(X)$ be the set of cells whose three
letters all lie in $X$. Since two letters determine at most one
cell, $|R(X)|\le|X|^2$ and each letter lies in at most $|X|$ cells of
$R(X)$. Put
\begin{equation}\label{eq:EX}
 E_X(\theta)=\sum_{e\notin R(X)}\norm{\theta_e}^2,\qquad
 E_X(\theta)\le E(\theta)\le E_X(\theta)+\pi^2|X|^2 .
\end{equation}
If a cell $f$ contains no letter of $X$, then $\Phi_f=0$ on $R(X)$.

\subsection{A quadratic identity}

For $\xi\in\R^V$ put $\norm\xi^2=\sum_v\xi_v^2$. Let $\cH\subset\R^V$ be
the following subspace. For Latin squares, $\cH$ is the set of $\xi$ whose sums over
the rows, over the columns and over the symbols are equal. For Steiner triple
systems, $\cH=\R^V$. For
Latin squares, the orthogonal complement of $\cH$ is the space of
\emph{real gauges}, that is, vectors that are constant on each type
with three constants of sum $0$. For Steiner triple systems the only real gauge
is $0$.

\begin{lemma}\label[lemma]{lem:quad}
\begin{enumerate}
\item[(i)] If $\xi\in\cH$ then $\sum_e\xi_e^2=q\norm\xi^2+
a(\sum_v\xi_v)^2$, with $a=\frac23$ for Latin squares and $a=1$ for
Steiner triple systems.
\item[(ii)] If $\xi\in\R^V$ is supported on a set $V'\subset V$ then
$\sum_e\xi_e^2\ge(q-2|V'|)\norm\xi^2$.
\item[(iii)] For all $\xi\in\R^V$ we have $\sum_e\xi_e^2\le3\rho\norm\xi^2$,
$\sum_{e\in R(X)}\xi_e^2\le3|X|\,\norm\xi^2$, and
$\sum_{e\ni v}(\xi_e-\xi_v)^2\le2\norm\xi^2$ for each letter $v$.
\end{enumerate}
\end{lemma}
\begin{proof}
Expanding the squares, $\sum_e\xi_e^2=\rho\norm\xi^2+\sum\xi_v\xi_{v'}$, where
the last sum is over ordered pairs of distinct letters in a common cell. For
Steiner triple systems it is $(\sum\xi_v)^2-\norm\xi^2$. For Latin squares it is
$2(A_1A_2+A_1A_3+A_2A_3)$, with $A_i=\sum_{v\in V_i}\xi_v$. On $\cH$ it
is $6A_1^2=\frac23(\sum_v\xi_v)^2$. In general it is at least
$-2(A_1^2+A_2^2+A_3^2)\ge-2|V'|\norm\xi^2$. This proves (i) and
(ii). For (iii), use $\xi_e^2\le3\sum_{v\in e}\xi_v^2$ and count the
cells containing a letter. In the last sum use
$(\xi_e-\xi_v)^2\le2\sum_{v'\in e\setminus\{v\}}\xi_{v'}^2$, and the fact that each
$v'\neq v$ is in at most one cell with $v$.
\end{proof}

\subsection{Conventions}\label{sec:conv}

From now on $\ell=\log n$. The letters $C,c>0$ denote constants that
may change from line to line. They are absolute in \cref{sec:arith}, and
depend only on $\alpha$ and $m$ afterwards. The order $n$ is always assumed large
in terms of these parameters, and all $O(\cdot)$ and $o(\cdot)$ are uniform in
$\cS$ and in $k_1,\dots,k_m$. We use the parameters
\begin{equation}\label{eq:parameters}
 T=\ell^4,\qquad\zeta=\ell^{-3},\qquad K_*=\ell^{10} .
\end{equation}

\section{The arithmetic lemma}\label{sec:arith}

Given real numbers $\delta=(\delta_e)_{e\in\cS}$, put
\[
 \Psi_f(\delta)=\sum_e\Phi_f(e)\delta_e\qquad(f\in\cS).
\]
Let $\theta$ be a phase and suppose $\delta_e\equiv\theta_e\pmod{2\pi}$ for all $e$.
Since $\Phi_f$ is integer-valued, \eqref{eq:weight} gives
\begin{equation}\label{eq:wsum}
 \Psi_f(\delta)\equiv w\sum_v\theta_v\pmod{2\pi}\qquad\text{for every
 cell }f.
\end{equation}
So $\Psi_f(\delta)$ determines $\sum_v\theta_v$ up to a multiple of
$2\pi/w$. The next lemma removes this ambiguity when $\delta$ is
close to a real solution $e\mapsto b_e=\sum_{v\in e}b_v$.

\begin{lemma}\label[lemma]{lem:arith}
There is an absolute constant $C$ such that the following holds for
integers $K\ge1$ and $n\ge CK^C$. Let $\theta\in\T^V$, let
$\delta_e\equiv\theta_e\pmod{2\pi}$ be real numbers, and let $b\in\R^V$ satisfy
$\sum_e|\delta_e-b_e|\le K$. Then there is a number $\Psi^*$ with
$\Psi_f(\delta)=\Psi^*$ for all but at most $8nK$ cells $f$. If
moreover $\cS$ is a Latin square of odd order, or a Steiner triple
system of order $n\equiv3\pmod6$, then
\begin{equation}\label{eq:arith}
 \sum_{v\in V}\theta_v\equiv\frac{\Psi^*}w\pmod{2\pi}.
\end{equation}
\end{lemma}

The last statement fails in the other cases. For the table of $\Z_n$ with
$n$ even, take the phase of \cref{sec:idea}. For a
Steiner triple system of order $n\equiv1\pmod6$ take
$\theta_v=2\pi/3$ for all $v$. In both cases we can choose
$\delta=0$ and $b=0$, so $\Psi^*=0$, but $\sum_v\theta_v\not\equiv0$.

\subsection{Reduction}

Throughout this section $n\geq CK^C$ with $C$ large. Let
$\delta'_e=\delta_e-b_e$. By \eqref{eq:weight},
$\Psi_f((b_e)_e)=w\sum_vb_v$ for every $f$. By \cref{lem:weight},
$\sum_f|\Psi_f(\delta')|\le4n\sum_e|\delta'_e|\le4nK$. So
$|\Psi_f(\delta')|<\frac12$ for all but at most $8nK$ cells $f$. For these cells
the numbers $\Psi_f(\delta)$ differ by less than $1$, and they are congruent
modulo $2\pi$ by \eqref{eq:wsum}. Hence they are equal. This defines
$\Psi^*$, and $|\Psi^*-w\sum_vb_v|<\frac12$. By \eqref{eq:wsum},
\[
 j_f=\frac{\Psi^*-\Psi_f(\delta)}{2\pi}
\]
is an integer for every cell $f$. If $j_f\ne0$ then
$|\Psi_f(\delta')|\ge2\pi-\frac12$, so
$2\pi|j_f|\le|\Psi_f(\delta')|+\frac12\le1.1\,|\Psi_f(\delta')|$. Summing over $f$ we get
\begin{equation}\label{eq:jsum}
 \sum_f|j_f|\le nK .
\end{equation}
Let $\Delta=\sum_e\delta_e$ and $\Delta_v=\sum_{e\ni v}\delta_e$. By
\cref{lem:weight}, $\sum_{f\ni v}\Psi_f(\delta)=w\Delta$ for every
letter $v$. So the sums of $j$ over all stars are equal to the same
integer
\begin{equation}\label{eq:J}
 J=\sum_{f\ni v}j_f=\frac{\rho\Psi^*-w\Delta}{2\pi}.
\end{equation}
Put $a_v=(\Delta_v-\frac13\Psi^*)/q$ and
$\varphi=\theta-a\in\T^V$. By the definition of $\Phi_e$,
$\Psi_e(\delta)=\sum_{v\in e}\Delta_v-q\delta_e$. Therefore
\begin{equation}\label{eq:phi}
 \varphi_e\equiv\delta_e-a_e=\frac{\Psi^*-\Psi_e(\delta)}q
 =\frac{2\pi j_e}q\pmod{2\pi}.
\end{equation}
For a letter $v$ let $|j|_v=\sum_{e\ni v}|j_e|$.

\subsection{Latin squares of odd order}

Here $q=\rho=n$ and $w=2$.

\emph{It suffices to show that $J$ is even.} Choose real numbers
$\widehat\theta_v\equiv\theta_v\pmod{2\pi}$ and let
$\widehat\sigma=\sum_v\widehat\theta_v$. Then $\Delta=n\widehat\sigma-2\pi N$ for some integer
$N$, and \eqref{eq:J} gives
\[
 n\cdot\frac{2\widehat\sigma-\Psi^*}{2\pi}=2N-J .
\]
By \eqref{eq:wsum}, $(2\widehat\sigma-\Psi^*)/2\pi$ is an integer.
If $J$ is even it is even, because $n$ is odd. Then
$\widehat\sigma\equiv\Psi^*/2\pmod{2\pi}$, as claimed.

\emph{Labels.} Let $v\in V_1$. Then $\Delta_v\equiv
n\theta_v+\sum_{v'\in V_2\cup V_3}\theta_{v'}$, so $n\varphi_v\equiv n\theta_v-\Delta_v+\frac13\Psi^*$ does
not depend on $v\in V_1$. The same holds for the other types. So there are
constants $\beta_1,\beta_2,\beta_3\in\T$ and $\psi_v\in\Z_n$ such that
$\varphi_v=\beta_i+\frac{2\pi}n\psi_v$ for $v\in V_i$. By
\eqref{eq:phi}, $\beta_1+\beta_2+\beta_3$ is a multiple of
$\frac{2\pi}n$. Changing $\beta_3$ and all $\psi_v$, $v\in V_3$, we may
assume $\beta_1+\beta_2+\beta_3=0$. Then
\begin{equation}\label{eq:labels}
 \psi_{v_1}+\psi_{v_2}+\psi_{v_3}\equiv j_e\pmod n
 \qquad\text{for every cell }e=\{v_1,v_2,v_3\}.
\end{equation}
Let $K_1=100K$. Call $v$ \emph{good} if $|j|_v\le K_1$. By
\eqref{eq:jsum} at most $\frac n{100}$ letters of each type are not
good.

\emph{Counting functions.} For $t\in\Z_n$ let $\mu_i(t)$ be the number of
$v\in V_i$ with $\psi_v=t$. Since $\sum_t(\mu_i(t)-1)=0$, there is
a function $F_i:\Z_n\to\Z$ with
\[
 F_i(t+1)-F_i(t)=\mu_i(t)-1 .
\]
We call $F_i$ a counting function of the multiset
$\{\psi_v:v\in V_i\}$. It is unique up to a constant. Suppose we move
one element of a multiset from $p$ to $p+j$, where $j\in\Z$, in $|j|$ unit
steps. The new counting function is the old one minus $h$, up to a
constant, where $h(t)$ is the signed number of steps between $t-1$ and
$t$. Clearly $\sum_th(t)=j$ and $\sum_t|h(t)|=|j|$.

Let $v\in V_i$, and let $i'<i''$ be the two other types. By
\eqref{eq:labels} the multiset $\{\psi_{v''}:v''\in V_{i''}\}$ is
obtained from $\{-\psi_v-\psi_{v'}:v'\in V_{i'}\}$ by moving the element
of each cell $e\ni v$ by $j_e$. The function
$t\mapsto-F_{i'}(1-\psi_v-t)$ is a counting function of the
latter multiset, since its increment at $t$ is
$\mu_{i'}(-\psi_v-t)-1$. Hence there are an integer $c_v$ and a function $h_v:\Z_n\to\Z$ with
\begin{equation}\label{eq:counting}
 F_{i''}(t)+F_{i'}(1-\psi_v-t)=c_v-h_v(t),\qquad
 \sum_th_v(t)=J,\qquad\sum_t|h_v(t)|\le|j|_v .
\end{equation}
Let $A_i=\sum_tF_i(t)$. Summing \eqref{eq:counting} over $t$ we get
$nc_v=A_{i'}+A_{i''}+J$. So $c_v$ depends only on the type $i$ of $v$, and
we write it $c_i$. Adding the three relations,
$n(c_1+c_2+c_3)=2(A_1+A_2+A_3)+3J$. Since $n$ is odd,
\begin{equation}\label{eq:parity}
 c_1+c_2+c_3\equiv J\pmod2 .
\end{equation}

\emph{Case A.} Suppose $\mu_i(t)\le\frac n{5K_1}$ for all $i$ and $t$. Choose good letters
$v_i\in V_i$, $i=1,2,3$, uniformly and independently. They need not
form a cell. Since $2$ is invertible in $\Z_n$ we can define
\begin{align*}
 t_1&=\tfrac12(1+\psi_{v_1}-\psi_{v_2}-\psi_{v_3}),&
 t_2&=\tfrac12(1-\psi_{v_1}+\psi_{v_2}-\psi_{v_3}),\\
 t_3&=\tfrac12(1-\psi_{v_1}-\psi_{v_2}+\psi_{v_3}).
\end{align*}
Then $t_2+t_3=1-\psi_{v_1}$, $t_1+t_3=1-\psi_{v_2}$ and
$t_1+t_2=1-\psi_{v_3}$. Fix $v_1$ and $v_2$. The function $h_{v_1}$ is nonzero at
at most $K_1$ points, and $t_3$ takes a given value for only one
value of $\psi_{v_3}$. So
\[
 \Prob(h_{v_1}(t_3)\ne0)\le K_1\cdot\frac{n/(5K_1)}{0.99\,n}<\frac14 .
\]
In the same way, $\Prob(h_{v_2}(t_3)\ne0)<\frac14$, and
$\Prob(h_{v_3}(t_2)\ne0)<\frac14$ by fixing $v_1$ and $v_3$. So for some
choice all three values vanish. Then \eqref{eq:counting} gives
\[
 F_3(t_3)+F_2(t_2)=c_1,\qquad F_3(t_3)+F_1(t_1)=c_2,\qquad
 F_2(t_2)+F_1(t_1)=c_3 .
\]
The sum $c_1+c_2+c_3$ is even, and $J$ is even by \eqref{eq:parity}.

\emph{Case B.} Suppose $\mu_i(t)>\frac n{5K_1}$ for some $i$ and $t$. Let $\{i,i',i''\}=\{1,2,3\}$ and let $v\in V_i$
be good. By \eqref{eq:labels} the multisets $\{\psi_{v''}\}_{v''\in V_{i''}}$
and $\{-\psi_v-\psi_{v'}\}_{v'\in V_{i'}}$ differ by moving at most
$K_1$ elements. So
\begin{equation}\label{eq:reflect}
 \sum_t|\mu_{i''}(t)-\mu_{i'}(-\psi_v-t)|\le2K_1 .
\end{equation}
In particular, for each $i$ there is a label $x_i$ with
$\mu_i(x_i)\ge\frac n{5K_1}-2K_1\ge\frac n{6K_1}$. Let $v,\bar v\in V_i$ be
good and $d=\psi_v-\psi_{\bar v}$. Apply \eqref{eq:reflect} to $v$ at $t$ and to
$\bar v$ at $t+d$. Since $-\psi_{\bar v}-(t+d)=-\psi_v-t$, we get
\[
 \sum_t|\mu_{i''}(t)-\mu_{i''}(t+d)|\le4K_1 .
\]
Let $D_i\subset\Z_n$ be the subgroup generated by all such differences
$d$, for the type $i$. Let $Y_a$ be the set of points that can be reached from $x_{i''}$ in
at most $a$ steps of the form $\pm d$. For $a\le12K_1$ and $t\in Y_a$,
\[
 \mu_{i''}(t)\ge\frac n{6K_1}-48K_1^2\ge\frac n{12K_1},
\]
so $|Y_a|\le12K_1$. The sets $Y_0\subset Y_1\subset\dots\subset Y_{12K_1}$ therefore
cannot be strictly increasing. So $Y_a=Y_{a+1}$ for some $a<12K_1$, which means
that $Y_a=x_{i''}+D_i$. Hence $|D_i|\le12K_1$. Let
$N=|D_1||D_2||D_3|$. This number is \emph{odd}, because each
$|D_i|$ divides $n$, and $N\le(12K_1)^3$. By construction $N\psi$ is constant on the
good letters of each type.

Multiply \eqref{eq:labels} by $N$. The labels $N\psi_v$ and the integers
$Nj_e$ satisfy the same relation, the star sums of $Nj$ are $NJ$, and
$\sum_e|Nj_e|\le nK'$ with $K'=NK$. At most $0.03n^2$
cells contain a letter that is not good, and at most $nK$ cells have
$j_e\ne0$. So some cell has three good letters and $j_e=0$. This shows that the
constant values of $N\psi$ on the good letters of the three types have
sum $0$. Subtracting them we obtain $\psi'_v\in\Z_n$ such that
\[
 \psi'_{v_1}+\psi'_{v_2}+\psi'_{v_3}\equiv Nj_e\pmod n\quad(e\in\cS),
 \qquad\psi'_v=0\ \text{ if }v\text{ is good}.
\]
Let $\widehat\psi_v\in(-\frac n2,\frac n2)$ be the integer representing
$\psi'_v$.
\begin{itemize}
\item We have $|\widehat\psi_v|<\frac n8$ for every $v$. Otherwise the cells
$e\ni v$ whose two other letters are good, at least $0.98n$ in
number, satisfy $|Nj_e|\ge|\widehat\psi_v|\ge\frac n8$. This contradicts
$\sum|Nj_e|\le nK'$.
\item So $|\widehat\psi_e|<\frac{3n}8$ for every cell $e$. Since
$\widehat\psi_e\equiv Nj_e\pmod n$, we have $\widehat\psi_e=Nj_e$ in
$\Z$ unless $|Nj_e|\ge\frac{5n}8$. This happens for at most $2K'$
cells.
\item Choose a good letter $v_i$ of each type in none of these cells.
Let $\Sigma_i=\sum_{v\in V_i}\widehat\psi_v$. Since $\widehat\psi_{v_i}=0$, summing
$\widehat\psi_e=Nj_e$ over the stars of $v_1,v_2,v_3$ gives
$NJ=\Sigma_2+\Sigma_3=\Sigma_1+\Sigma_3=\Sigma_1+\Sigma_2$.
\end{itemize}
Hence $\Sigma_1=\Sigma_2=\Sigma_3$ and $NJ=2\Sigma_1$ is even. Since
$N$ is odd, $J$ is even. This proves \cref{lem:arith} for Latin
squares.

\subsection{Steiner triple systems of order \texorpdfstring{$n\equiv3\pmod6$}{n = 3 mod 6}}

Here $\rho=\frac{n-1}2$, $q=\frac{n-3}2$ and $w=3$. By \eqref{eq:J},
$3\Delta=\rho\Psi^*-2\pi J$. Since $\rho-\frac n3=\frac q3$,
\[
 \sum_va_v=\frac{3\Delta-\frac n3\Psi^*}q=\frac{\Psi^*}3-\frac{2\pi J}q .
\]
So \eqref{eq:arith} is equivalent to
\begin{equation}\label{eq:goal}
 \sum_v\varphi_v\equiv\frac{2\pi J}q\pmod{2\pi}.
\end{equation}

\emph{Step 1. At most three clusters.} Let $z_v=e^{\ii\varphi_v}$ and
$S=\sum_vz_v$. For a block $e=\{v,v',v''\}$ we have
$z_{v'}+z_{v''}=\overline{z_v}(\overline{z_{v'}}+\overline{z_{v''}})e^{\ii\varphi_e}$.
We sum over the blocks containing $v$, use \eqref{eq:phi} and
multiply by $z_v^2$. This gives
\[
 |\Pi(z_v)|\le\frac{4\pi|j|_v}q,\qquad
 \Pi(z)=z^3-Sz^2+\overline Sz-1 .
\]
Call $v$ \emph{good} if $|j|_v\le300K$. By \eqref{eq:jsum},
$\sum_v|j|_v\le3nK$, so at most $\frac n{100}$ letters are not good. For a good letter,
the product of the distances from $z_v$ to the three roots of $\Pi$ is at most
$CK/n$. So $z_v$ is within $n^{-1/4}$ of a root. This gives a partition
of the good letters into at most three sets, and in each of them the angles
$\varphi_v$ lie in a set of diameter at most $4n^{-1/4}$ in $\T$. If two sets
have distance at most $100$ times the current bound on the diameters, we merge
them and multiply the bound by $102$. This happens at most twice. We obtain
\emph{clusters} $\cU_i$, $i\in I$, with $1\le|I|\le3$, and a number $\varpi$ with
\[
 4n^{-1/4}\le\varpi\le n^{-1/5},
\]
such that each cluster has angular diameter at most $\varpi$ and two
different clusters have distance greater than $100\varpi$. Let
$\beta_i$ be the angle of some element of $\cU_i$. For $x,y\in\T$ and
$\eps>0$ write $x\approx_\eps y$ if $\norm{x-y}\le\eps$.

Call a block $e$ \emph{calm} if $\frac{2\pi|j_e|}q\le\varpi$. By
\eqref{eq:jsum} at most $n^{1/3}$ blocks are not calm.

\emph{Step 2. Relations between clusters.} The largest cluster has at least $0.33n$
elements. The intervals $[0.28n,0.30n)$, $[0.25n,0.27n)$ and
$[0.22n,0.24n)$ are disjoint, and at most two clusters have their size
in one of them. So there is $\tau\in\{0.30n,0.27n,0.24n\}$ such that no cluster size lies in
$[\tau-0.02n,\tau)$. Call the cluster $\cU_l$ \emph{big} if
$|\cU_l|\ge\tau$. Let $\cK\neq\varnothing$ be the set of indices of big clusters.

Let $i\in I$ and $l\in\cK$. Fix $v\in\cU_i$. For all but at most
$\frac n{90}$ letters $v'\in\cU_l$, the block $\{v,v',v''\}$ exists, is calm, and
$v''$ is good. If $v''\in\cU_k$, then
$\beta_i+\beta_l+\beta_k\approx_{4\varpi}0$. Two such indices $k$ would have
their $\beta_k$ within $8\varpi$, so they are equal. Hence $k=k(i,l)$ depends only on $i$ and $l$. The map $v'\mapsto v''$ is
injective, so $|\cU_k|\ge\tau-0.02n$. By the choice of $\tau$, the cluster $\cU_k$ is
big. Now apply the same to $(i,k)$. We find
$\beta_{k(i,k)}\approx_{8\varpi}\beta_l$, so $k(i,k)=l$. Thus
$l\mapsto k(i,l)$ is an involution of $\cK$ for every $i$. Summing
$\beta_i+\beta_l+\beta_{k(i,l)}\approx_{4\varpi}0$ over $l\in\cK$,
\begin{equation}\label{eq:clusters}
 |\cK|\beta_i+2\sum_{l\in\cK}\beta_l\approx_{4|\cK|\varpi}0
 \qquad(i\in I).
\end{equation}
Let $I=\{1,\dots,|I|\}$, numbered so that $\cU_1$ is the largest cluster. We show that there is
a set $\cR\subset\T$ of $|I|$ angles such that each cluster
lies within $21\varpi$ of an element of $\cR$, different clusters
correspond to different elements, and every cluster is big.
\begin{itemize}
\item \emph{$|\cK|=1$.} Then $\beta_i\approx_{4\varpi}-2\beta_1$ for
all $i$, so there is only one cluster. Since $3\beta_1\approx_{4\varpi}0$, we can take
$\cR=\{\alpha\}$ with $3\alpha=0$.
\item \emph{$|\cK|=2$.} Let $\cK=\{1,l\}$. By \eqref{eq:clusters},
$2\beta_i\approx_{16\varpi}2\beta_1$ for all $i$, so $\beta_i$ is
within $8\varpi$ of $\beta_1$ or of $\beta_1+\pi$. Clusters are more than
$100\varpi$ apart, so there are only two, and
$\beta_l\approx_{8\varpi}\beta_1+\pi$. Now \eqref{eq:clusters} with
$i=1$ gives $6\beta_1\approx_{24\varpi}0$, and $\beta_1$ is within
$4\varpi$ of a multiple $x$ of $\frac\pi3$. One of $x$ and $x+\pi$ is a multiple of
$\frac{2\pi}3$. Call it $\alpha$, and take $\cR=\{\alpha,\alpha+\pi\}$, with
$3\alpha=0$.
\item \emph{$|\cK|=3$.} By \eqref{eq:clusters},
$3\beta_i\approx_{24\varpi}3\beta_1$, so $\beta_i$ is within $8\varpi$
of $\beta_1+\frac{2\pi}3\Z$. Since clusters are far apart, all three
classes occur. So $\sum_l\beta_l\approx_{16\varpi}3\beta_1$, and
\eqref{eq:clusters} gives $9\beta_1\approx_{44\varpi}0$. Hence
$\beta_1$ is within $5\varpi$ of a multiple of $\frac{2\pi}9$. We
take $\cR=\{\frac{2\pi}9t,\frac{2\pi}9(t+3),\frac{2\pi}9(t+6)\}$ with
$t\in\{0,1,2\}$.
\end{itemize}
In each case one checks that $-\alpha'-\alpha''\in\cR$ for all
$\alpha',\alpha''\in\cR$. Now let $v$ be any letter. Since
$|\cU_1|\ge0.33n$, there is a calm block $\{v,v',v''\}$ with
$v'\in\cU_1$ and $v''$ good. So $\varphi_v$ is within $43\varpi$ of
$-\alpha'-\alpha''$ for some $\alpha',\alpha''\in\cR$. We conclude
that for \emph{every} letter $v$,
\[
 \varphi_v\equiv\varphi^0_v+\xi_v\pmod{2\pi},\qquad \varphi^0_v\in\cR,\quad
 \xi_v\in\R,\quad|\xi_v|\le50\varpi,
\]
and $\varphi^0_v$ and $\xi_v$ are unique. The elements of a cluster have as $\varphi^0$ the
corresponding element of $\cR$. So for each $\alpha'\in\cR$ the set
$V^{\alpha'}=\{v:\varphi^0_v=\alpha'\}$ has more than $0.2n$ elements.

\emph{Step 3. Most relations are exact.} By \eqref{eq:phi},
$\varphi^0_e+\xi_e\equiv\frac{2\pi j_e}q$, and $|\xi_e|\le150\varpi$. In
all cases $\varphi^0_e$ is $0$, $\pi$ or $\pm\frac{2\pi}3$. If $\varphi_e^0\ne0$, or if
$\xi_e\ne\frac{2\pi j_e}q$ as real numbers, then
$\frac{2\pi|j_e|}q\ge\frac12$. By \eqref{eq:jsum} there are at most $4\pi nK/q\le30K$
such blocks. We call the letters of these
blocks \emph{touched}. There are at most $90K$ touched letters, so each $V^{\alpha'}$ contains an
untouched letter. Let $v$ be untouched. The map $v'\mapsto v''$, where
$\{v,v',v''\}$ is a block, is an involution of $V\setminus\{v\}$
without fixed points, and $\varphi^0_{v''}=-\varphi^0_v-\varphi^0_{v'}$.

\begin{itemize}
\item \emph{The sets $\cR=\frac{2\pi}9\{1,4,7\}$ and
$\cR=\frac{2\pi}9\{2,5,8\}$ do not occur.} In the first case write
$V^1,V^4,V^7$ for the three sets. An untouched $v\in V^1$ exchanges
the labels $1$ and $7$, because $-1-1\equiv7\pmod9$. So
$|V^1|-1=|V^7|$. Similarly, $v\in V^4$ exchanges $4$ and $1$, so
$|V^4|-1=|V^1|$, and $v\in V^7$ exchanges $7$ and $4$, so
$|V^7|-1=|V^4|$. The sum of the three equations is $-3=0$, a contradiction. The second case is
the same with opposite signs.
\item \emph{$\cR=\{\alpha\}$ with $3\alpha=0$.} Then
$\sum_v\varphi^0_v=n\alpha=0$, because $3\mid n$.
\item \emph{$\cR=\{\alpha,\alpha+\pi\}$ with $3\alpha=0$.} An untouched $v\in V^\alpha$ gives an
involution of $V^{\alpha+\pi}$ without fixed points. So $|V^{\alpha+\pi}|$
is even and $\sum_v\varphi^0_v=n\alpha+\pi|V^{\alpha+\pi}|=0$.
\item \emph{$\cR=\{0,\frac{2\pi}3,\frac{4\pi}3\}$.} An untouched
$v\in V^0$ gives $|V^{2\pi/3}|=|V^{4\pi/3}|$. An untouched $v\in V^{2\pi/3}$
gives $|V^0|=|V^{4\pi/3}|$. So the three sets have size $\frac n3$, and
$\sum_v\varphi^0_v=\frac n3\cdot2\pi=0$ in $\T$.
\end{itemize}
Thus $\sum_v\varphi^0_v=0$ in all cases.

\emph{Step 4. Conclusion.} Let $\Xi=\sum_v\xi_v$. If $v$ is untouched,
then $\xi_e=\frac{2\pi j_e}q$ for all $e\ni v$, and
\[
 q\xi_v+\Xi=\sum_{e\ni v}\xi_e=\frac{2\pi J}q .
\]
Only $O(nK)$ blocks contain a touched letter or have $j_e\ne0$. So there is a block
$f$ with three untouched letters and $j_f=0$, hence $\xi_f=0$. Adding the
relation for the three letters $v\in f$ we get $3\Xi=3\cdot\frac{2\pi J}q$. So
$\sum_v\varphi_v\equiv\sum_v\varphi^0_v+\Xi\equiv\frac{2\pi J}q$, which
is \eqref{eq:goal}. This completes the proof of \cref{lem:arith}.\qed

\section{Choice of the probabilities}\label{sec:prob}

Fix $\alpha\in(0,\frac13)$. For an integer $k$ we write
$\kappa=k/\rho$. The aim of this section is the following statement.
Recall the parameters \eqref{eq:parameters}.

\begin{proposition}\label[proposition]{prop:prob}
Let $n\ge n_0(\alpha)$. There are a set $X\subset V$ and a set
$G\subset\cS$ of cells without letters in $X$, depending only on $\cS$,
with the following properties.
\begin{enumerate}
\item[(a)] $|X|\le\ell^{30}$ and $|\cS\setminus G|\le n\ell^{31}$, and every
letter $v\notin X$ lies in at most $\zeta n$ cells that have no letter in $X$ and
are not in $G$.
\item[(b)] If $E_X(\theta)\le T$, then $\norm{\theta_e}\le\ell^{-6}$ for
all $e\notin R(X)$.
\end{enumerate}
Moreover, for every admissible $k$ with $\alpha\le\kappa\le\frac23-\alpha$
there is a function $p:\cS\to[0,1]$ satisfying the following conditions.
\begin{enumerate}
\item[(c)] $\sum_{e\ni v}p_e=k$ for every letter $v$.
\item[(d)] $p_e=0$ for $e\in R(X)$, $\frac\kappa2-C\zeta\le
p_e\le\frac{3\kappa}2+C\zeta$ for $e\notin R(X)$, and
$|p_e-\kappa|\le C\zeta$ for $e\in G$.
\item[(e)] If $E_X(\theta)\le T$, and $\delta_e\in(-\pi,\pi]$
represents $\theta_e$, then
\[
 \sum_{e\notin R(X)}p_e\delta_e\equiv
 k\sum_v\theta_v+O(n^{-10})\pmod{2\pi}.
\]
\end{enumerate}
\end{proposition}

Property (e) gives the correct phase in the regions of low energy. If the $p_e$ were
integers it would follow at once from (c), without the error term. The
idea is to choose $p$ such that, on all relevant $\delta$, it behaves
like an integral weight.

\subsection{Low-energy directions}\label{sec:directions}

We construct $X$ together with a finite family $\Lambda$ of phases. Write
$D=|\Lambda|$. At each time the following holds.
\begin{enumerate}
\item[(I1)] No sum $\sum_{\lambda\in\Lambda}c_\lambda\lambda$ with
$c\in\{-1,0,1\}^\Lambda\setminus\{0\}$ is close to $0$.
\item[(I2)] For $\lambda\in\Lambda$ and $e\notin R(X)$ we have
$\norm{\lambda_e}\le\ell^{-8}$. We denote by $\delta_e(\lambda)$ the real number congruent
to $\lambda_e$ modulo $2\pi$ with $|\delta_e(\lambda)|\le\ell^{-8}$.
\item[(I3)] $|X|\le\ell^{30}$, and $E(\lambda)\le\ell^{61}$ for
$\lambda\in\Lambda$.
\end{enumerate}
These properties imply $D\le2\ell$. Indeed, let
$D'=\min(D,\lceil\log_2(2n+1)\rceil)$ and take $D'$ elements of
$\Lambda$. By \eqref{eq:energysum} their $2^{D'}$ partial sums have energy at
most $D'^2\ell^{61}\le c_0n$. The difference of two of them is not close
to $0$, so it is far from $0$ by \cref{lem:closefar}. By
\cref{lem:packing}(i), $2^{D'}\le2n$. So $D'=D\le\log_2(2n)\le2\ell$.

We start with $X=\varnothing$ and $\Lambda=\varnothing$, and use two kinds of steps.

\emph{Step (A).} Suppose there is a phase $\theta$ with $E_X(\theta)\le T$ that is
close to no sum $\sum c_\lambda\lambda$ with
$c\in\{-1,0,1\}^\Lambda$. Then we add $\theta$ to $\Lambda$, and we add to $X$
the letters of all cells $e\notin R(X)$ with
$\norm{\theta_e}>\ell^{-8}$. There are at most $T\ell^{16}$ such cells, so we add
at most $3\ell^{20}$ letters. Clearly (I1) and (I2) still hold. By
\eqref{eq:EX}, $E(\theta)\le T+\pi^2|X|^2\le\ell^{61}$, with the old set $X$.

If step (A) is impossible and $D=0$, we stop.

\emph{Step (B).} Suppose that step (A) is not possible and $D\ge1$. For
$x\in\R^\Lambda$ and $e\notin R(X)$ let
$\delta_e(x)=\sum_\lambda x_\lambda\delta_e(\lambda)$, and let
\[
 \norm x_X=\min_{b\in\R^V}\sum_{e\notin R(X)}|\delta_e(x)-b_e|
 +n^{-20}\max_\lambda|x_\lambda| .
\]
This is a norm on $\R^\Lambda$, and it can only decrease when $X$ grows.
Choose $x^1,\dots,x^D$ in its unit ball with
$\Delta_X:=|\det(x^1,\dots,x^D)|$ maximal. If $x=\sum_ic_ix^i$, then
\begin{equation}\label{eq:auerbach}
 |c_i|\le\norm x_X\qquad(1\le i\le D),
\end{equation}
since replacing $x^i$ by $x/\norm x_X$ multiplies the determinant by
$c_i/\norm x_X$. Let $b^i\in\R^V$ attain the minimum for
$x^i$. For a cell $f$ without letters in $X$ put
\[
 \Psi_f(x)=\sum_{e\notin R(X)}\Phi_f(e)\delta_e(x),\qquad
 \load(f)=\sum_{e\notin R(X)}|\Phi_f(e)|\sum_{i=1}^D|\delta_e(x^i)-b^i_e| .
\]
If $f$ and $f'$ are two such cells, then $\Phi_f-\Phi_{f'}$ vanishes on $R(X)$ and its sums over
all stars are $0$. So for $x=\sum_ic_ix^i$ we may subtract
$\sum_ic_ib^i_e$ from $\delta_e(x)$, and \eqref{eq:auerbach} gives
\begin{equation}\label{eq:loadbound}
 |\Psi_f(x)-\Psi_{f'}(x)|\le\norm x_X\,(\load(f)+\load(f')).
\end{equation}
By \cref{lem:weight}, $\sum_f\load(f)\le4nD$. Let $B$ be the set of
cells $f$ without letters in $X$ and with $\load(f)>\ell^{-20}$. Then
$|B|\le8n\ell^{21}$. Let $X'$ consist of $X$ and of all letters outside $X$ that
lie in more than $\zeta n$ cells of $B$. Then
\begin{equation}\label{eq:added}
 |X'\setminus X|\le\frac{3|B|}{\zeta n}\le24\,\ell^{24}.
\end{equation}
We call the step \emph{stable} if $\norm x_{X'}\ge\frac1{2D}\norm x_X$ for
all $x\in\R^\Lambda$. Replace $X$ by $X'$ in all cases. If the step was
stable and step (A) is impossible for this new set, stop. Otherwise continue.

\emph{Termination.} There are at most $2\ell$ steps (A). Consider the steps (B) between two of
them, so that $\Lambda$ is fixed. A stable step is followed
by a step (A), or is the last one. Suppose a step is not stable. Then there is $y$ with
$\norm y_{X'}\le1$ and $\norm y_X>2D$. Writing $y=\sum c_ix^i$ we have
$\norm y_X\le\sum|c_i|$, so $|c_i|>2$ for some $i$. Replacing $x^i$ by $y$
shows that $\Delta_{X'}\ge2\Delta_X$. On the other hand
\[
 n^{-20}\max|x_\lambda|\le\norm x_X\le n^3\max|x_\lambda|
\]
implies $n^{-3D}\le\Delta_X\le D^Dn^{20D}$, and $\Delta_X$ does not
decrease when $X$ grows. So there are at most $C\ell^2$ unstable steps
for each $\Lambda$, and at most $C\ell^3$ steps (B) in total. Hence we always
have $|X|\le2\ell\cdot3\ell^{20}+C\ell^3\cdot24\ell^{24}\le\ell^{30}$. This
confirms (I3), and the procedure stops.

\emph{Result.} If $\Lambda=\varnothing$ at the end, then
$X=\varnothing$, and we put $G=\cS$. Otherwise we rename the sets of the last step
(B). Let $X^-$ be the set $X$ before this step and $B^-$ the set $B$
used in it. From now on $X$ is the final set, called $X'$ above. Let $G$ be the
set of cells without letters in $X$ that are not in $B^-$. Then (a) holds,
since $|\cS\setminus G|\le|X|\rho+8n\ell^{21}\le n\ell^{31}$, and a letter outside $X$
lies in at most $\zeta n$ cells of $B^-$. For $f,f'\in G$, \eqref{eq:loadbound} for
$X^-$ and stability give
\begin{equation}\label{eq:G}
 |\Psi_f(x)-\Psi_{f'}(x)|\le2\ell^{-20}\norm x_{X^-}
 \le4D\ell^{-20}\norm x_X\qquad(x\in\R^\Lambda).
\end{equation}
Here it does not matter whether $\Psi_f$ is defined with $X^-$ or with $X$, because
$\Phi_f$ vanishes on $R(X)$.

\emph{Proof of (b).} Let $E_X(\theta)\le T$. Step (A) is not
possible with the final set $X$. So there are $c\in\{-1,0,1\}^\Lambda$,
a gauge $\gamma$ and real numbers $\xi_v\in(-\pi,\pi]$ such that
\begin{equation}\label{eq:decomposition}
 \theta=\gamma+\sum_\lambda c_\lambda\lambda+\xi\ \text{ in }\T^V,
 \qquad \sum_v\xi_v^2\le\frac{C_1}nE\Big(\theta-\sum_\lambda c_\lambda\lambda\Big)
 \le\frac{\ell^{64}}n .
\end{equation}
For $e\notin R(X)$ the real number $\delta_e(c)+\xi_e$ is congruent to
$\theta_e$, and its absolute value is at most
$D\ell^{-8}+3\ell^{32}n^{-1/2}\le\ell^{-6}$. This proves (b), and we also see that
$\delta_e=\delta_e(c)+\xi_e$ in (e).

\subsection{The case \texorpdfstring{$\Lambda=\varnothing$}{of an empty family}}
In this case $X=\varnothing$ and $G=\cS$. We take $p_e=\kappa$ for all $e$. Properties (c) and (d)
are clear. In (e) we have $\delta_e=\xi_e$, and
$\sum_ep_e\xi_e=\kappa\rho\sum_v\xi_v=k\sum_v(\theta_v-\gamma_v)$ in
$\T$. By \eqref{eq:gaugesum} this is $k\sum_v\theta_v$.

From now on $\Lambda\ne\varnothing$.

\subsection{Divisibility}
For each $\lambda\in\Lambda$ choose a real number
$\sigma(\lambda)\equiv\sum_v\lambda_v\pmod{2\pi}$, and extend $\sigma$
to a linear form on $\R^\Lambda$. Fix a cell $f_*\in G$. Let
$x\in\Z^\Lambda$. The numbers $\delta_e(x)$ represent the phase
$\sum x_\lambda\lambda$ on the cells $e\notin R(X)$, and $\Phi_{f_*}$
vanishes on $R(X)$. So \eqref{eq:wsum} gives
$\Psi_{f_*}(x)\equiv w\sigma(x)\pmod{2\pi}$. Hence the linear form
\[
 u(x)=\frac{\Psi_{f_*}(x)-w\sigma(x)}{2\pi}
\]
takes integer values on $\Z^\Lambda$.

\begin{lemma}\label[lemma]{lem:divisible}
Suppose that $w\nmid k$ for some admissible $k$. If $x\in\Z^\Lambda$ and
$\norm x_X<K_*$, then $u(x)\in w\Z$.
\end{lemma}
\begin{proof}
The hypothesis means that $\cS$ is a Latin square of odd order, or a
Steiner triple system with $3\mid n$, that is, $n\equiv3\pmod6$. Let
$\theta=\sum x_\lambda\lambda$. There is $b\in\R^V$ with
$\sum_{e\notin R(X)}|\delta_e(x)-b_e|<K_*$. For $e\in R(X)$
choose $\delta_e\equiv\theta_e$ with $|\delta_e-b_e|\le\pi$, and for
the other cells let $\delta_e=\delta_e(x)$. Then
$\sum_e|\delta_e-b_e|\le K_*+\pi|X|^2\le K$ for some integer
$K\le\ell^{61}$, and \cref{lem:arith} applies. By \eqref{eq:G}, the
values $\Psi_f(x)$, $f\in G$, differ by at most
$4D\ell^{-20}K_*<1$. They are congruent modulo $2\pi$ by \eqref{eq:wsum}, so they
are equal. By (a), $G$ contains more than $8nK$ cells, so the common value is
the number $\Psi^*$ of \cref{lem:arith}. We obtain
$\sigma(x)\equiv\Psi_{f_*}(x)/w\pmod{2\pi}$, which means that
$u(x)\in w\Z$.
\end{proof}

We now use a theorem of H{\aa}stad~\cite[Section~3, main theorem]{Hastad}. Let
$L$ be a lattice in a Euclidean space of dimension $D$ and $L^*$
its dual lattice. For every point $z$ there is a nonzero $y\in L^*$ such
that
\begin{equation}\label{eq:hastad}
 \frac{\operatorname{dist}(\ip yz,\Z)}{|y|}\ge\frac1{6D^2+1}
 \operatorname{dist}(z,L).
\end{equation}

\newpage
\begin{lemma}\label[lemma]{lem:transfer}
Let $u_0$ be a linear form on $\R^\Lambda$ such that
$\norm x_X\ge K_*$ whenever $x\in\Z^\Lambda$ and $u_0(x)\notin\Z$. Then
there is a linear form $u_1$ on $\R^\Lambda$ such that $u_1-u_0$ is integer-valued on
$\Z^\Lambda$ and
\[
 |u_1(x)|\le\frac{D(6D^2+1)}{2K_*}\norm x_X\qquad(x\in\R^\Lambda).
\]
\end{lemma}
\begin{proof}
Let $x^1,\dots,x^D$ be a basis satisfying \eqref{eq:auerbach} for the final set $X$. For
$x=\sum c_ix^i$ put $|x|=(D^{-1}\sum c_i^2)^{1/2}$. This is a
Euclidean norm. By \eqref{eq:auerbach}, $|x|\le\norm x_X$. Also
$\norm x_X\le\sum|c_i|\le D|x|$. Let $L$ be the lattice of linear forms that
are integer-valued on $\Z^\Lambda$, in the dual Euclidean space. Its dual lattice is
$\Z^\Lambda$ with the norm $|\cdot|$. If $u_0\in L$, take $u_1=0$. Otherwise
\eqref{eq:hastad} with $z=u_0$ gives a nonzero $y\in\Z^\Lambda$ with $u_0(y)\notin\Z$ and
\[
 \operatorname{dist}(u_0,L)\le\frac{6D^2+1}{2|y|}
 \le\frac{D(6D^2+1)}{2\norm y_X}\le\frac{D(6D^2+1)}{2K_*} .
\]
Let $u_1$ be the difference of $u_0$ and a nearest point of $L$. Then
$|u_1(x)|\le\operatorname{dist}(u_0,L)\,|x|$, and $|x|\le\norm x_X$.
\end{proof}

Let now $k$ be admissible with $\alpha\le\kappa\le\frac23-\alpha$. Write $k=wk_0+k'$ with
integers $k_0$ and $0\le k'<w$. If $k'\ne0$, then \cref{lem:divisible} shows that
the form $u_0=-\frac{k'}wu$ satisfies the hypothesis of
\cref{lem:transfer}. If $k'=0$ then $u_0=0$ and we take $u_1=0$. In both cases the linear form
$U=2\pi u_1$ satisfies
\begin{equation}\label{eq:U}
 U(x)\equiv-2\pi\frac{k'}wu(x)\pmod{2\pi}\quad(x\in\Z^\Lambda),\qquad
 |U(x)|\le\frac\zeta2\norm x_X\quad(x\in\R^\Lambda),
\end{equation}
because $D\le2\ell$ and $K_*=\ell^{10}$.

\subsection{Rounding}\label{sec:rounding}
Let $\nu$ be the uniform probability measure on $G$ and
\[
 p^\nu_e=\frac kw\sum_{f\in G}\nu(f)\Phi_f(e)
 =\frac kw\Big(\sum_{v\in e}\nu(v)-q\,\nu(e)\Big),\qquad
 \nu(v)=\sum_{f\ni v}\nu(f).
\]
By \eqref{eq:weight}, $\sum_{e\ni v}p^\nu_e=k$ for every $v$. If
$v\in X$ then $\nu(v)=0$. If $v\notin X$, then $v$ lies in at most $|X|$
cells with a letter in $X$ and, by (a), at most $\zeta n$ other cells outside $G$. So
\[
 \nu(v)=\frac{\rho+O(\zeta n)}{|G|}=\frac3{|V|}(1+O(\zeta)),\qquad
 \nu(e)=\frac3{\rho|V|}(1+O(\zeta))\quad(e\in G).
\]
Note that $\frac kw\cdot\frac3{|V|}=\frac\kappa2+O(\frac1n)$ and
$\frac kw\cdot\frac{3q}{\rho|V|}=\frac\kappa2+O(\frac1n)$ in both
structures. Hence, if $e$ has exactly $j$ letters outside $X$,
\begin{equation}\label{eq:pnu}
 p^\nu_e=\kappa+O(\zeta)\ \text{ if }e\in G,\qquad
 p^\nu_e=\frac{j\kappa}2+O(\zeta)\ \text{ if }e\notin G,\qquad
 p^\nu_e=0\ \text{ if }e\in R(X).
\end{equation}

Consider the set of $y=(y_f)_{f\in G}$ with $y_f\ge0$,
$\sum_fy_f=\frac kw$ and
$\sum_fy_f\Psi_f(\lambda)=\frac kw\sum_f\nu(f)\Psi_f(\lambda)$ for all
$\lambda\in\Lambda$. It is a compact polytope and contains $\frac kw\nu$. Let $y$ be one of
its vertices. Then $y$ has at most $D+1$ nonzero coordinates. Let $\lfloor
y_f\rfloor$ and $\{y_f\}$ be the integer and fractional parts. Since
$\sum y_f=k_0+\frac{k'}w$, we have $\sum_f\{y_f\}=h+\frac{k'}w$ for some
integer $h\ge0$. The integral weight
\[
 g=\sum_{f\in G}\lfloor y_f\rfloor\Phi_f+h\,\Phi_{f_*}
\]
vanishes on $R(X)$, and all its star sums are $wk_0=k-k'$. For
$x\in\R^\Lambda$ define
\[
 F(x)=\sum_{e\notin R(X)}\Big(g_e+\frac{k'}w\Phi_{f_*}(e)-p^\nu_e\Big)
 \delta_e(x)
 =\sum_{f\in G}\{y_f\}\big(\Psi_{f_*}(x)-\Psi_f(x)\big).
\]
By \eqref{eq:G},
$|F(x)|\le(D+1)4D\ell^{-20}\norm x_X\le\frac\zeta2\norm x_X$.

\subsection{Smoothing}
Let $\cW$ be the set of $W:\cS\to[-1,1]$ that vanish on $R(X)$ and
whose sums over all stars are $0$. In this subsection sums containing
$\delta_e(x)$ run only over $e\notin R(X)$. By duality between the $\ell^1$ and
$\ell^\infty$ norms,
\[
 \min_{b\in\R^V}\sum_{e\notin R(X)}|\delta_e(x)-b_e|
 =\max_{W\in\cW}\sum_eW_e\delta_e(x).
\]
Hence $\zeta\norm\cdot_X$ is the support function of the compact convex
set of linear forms
\[
 x\mapsto\zeta\sum_eW_e\delta_e(x)+\zeta n^{-20}\sum_\lambda
 y_\lambda x_\lambda,\qquad W\in\cW,\ \sum_\lambda|y_\lambda|\le1 .
\]
A linear form that is bounded by a support function belongs to the convex set. We apply this
to $F+U$, which is at most $\zeta\norm\cdot_X$. So there is $W\in\cW$ with
\[
 \zeta\sum_eW_e\delta_e(x)=F(x)+U(x)+O(n^{-20}\max|x_\lambda|)
 \qquad(x\in\R^\Lambda).
\]
We define $p=p^\nu+\zeta W$. Then (c) is clear, and (d) follows from
\eqref{eq:pnu}, because a cell outside $R(X)$ has $j\ge1$. In particular $0\le
p_e\le1$, as $\alpha\le\kappa\le\frac23-\alpha$.

\emph{Proof of (e).} Let $x\in\{-1,0,1\}^\Lambda$. All sums are over
$e\notin R(X)$, and congruences are modulo $2\pi$. By the
definitions of $W$ and $F$,
\[
 \sum p_e\delta_e(x)=\sum g_e\delta_e(x)+\frac{k'}w\Psi_{f_*}(x)+U(x)
 +O(n^{-20}).
\]
Since $g$ is integral, vanishes on $R(X)$ and has star sums $k-k'$, the first
sum is congruent to $(k-k')\sigma(x)$. By the definition of $u$, the second term equals
$k'\sigma(x)+2\pi\frac{k'}wu(x)$. By \eqref{eq:U} the last part is
cancelled by $U(x)$. So
\begin{equation}\label{eq:phase}
 \sum_{e\notin R(X)}p_e\delta_e(x)\equiv k\sigma(x)+O(n^{-20}).
\end{equation}
Let $E_X(\theta)\le T$ and use \eqref{eq:decomposition}. We have seen that
$\delta_e=\delta_e(c)+\xi_e$. By (c) and (d),
$\sum_{e\notin R(X)}p_e\xi_e=k\sum_v\xi_v$. With \eqref{eq:phase} for $x=c$ and
\eqref{eq:gaugesum},
\[
 \sum_{e\notin R(X)}p_e\delta_e\equiv
 k\sum_v\Big(\sum_\lambda c_\lambda\lambda_v+\xi_v\Big)+O(n^{-20})
 \equiv k\sum_v\theta_v+O(n^{-20}).
\]
This completes the proof of \cref{prop:prob}.\qed

\section{The integral and its Gaussian model}\label{sec:gauss}

\subsection{Random colouring}\label{sec:colouring}

Let $k_1,\dots,k_m$ be as in \cref{thm:partition}. We may assume that
$\alpha<\frac13$, since the statement for a smaller $\alpha$ is stronger. We order the $k_i$ so that
$k_m$ is the largest, and write $\kappa_i=k_i/\rho$. By \eqref{eq:largepart},
$\sum_{i<m}\kappa_i\le\frac23-\alpha$. So we can apply \cref{prop:prob} to each
$k_i$ with $i<m$. This gives functions $p^1,\dots,p^{m-1}$, with the
\emph{same} sets $X$ and $G$. Let
\[
 p^m=1-\sum_{i<m}p^i .
\]
All star sums of $p^m$ are $\rho-\sum_{i<m}k_i=k_m$. If $e\in R(X)$, then
$p^m_e=1$. If $e\notin R(X)$, then
$\sum_{i<m}p^i_e\le\frac32(\frac23-\alpha)+C\zeta\leq1-\alpha$. So with
$c=c(\alpha,m)>0$ we have
\begin{equation}\label{eq:prange}
 c\le p^i_e\le1-c\quad(e\notin R(X)),\qquad
 p^i_e=\kappa_i+O(\zeta)\quad(e\in G)\qquad(1\le i\le m).
\end{equation}

Give each cell $e$ a random colour, equal to $i$ with
probability $p^i_e$, independently. Let $\mathsf P$ be the
probability that for each $i$ the cells of colour $i$ form a
$k_i$-plex. It is enough to require this for $i<m$, because every star
has $\rho$ cells. Let $d=m-1$. We now consider vectors
$\theta=(\theta^1,\dots,\theta^d)$ of phases, that is, elements of the group
$(\T^V)^d$. For such $\theta$ we write
$\theta_v=(\theta^1_v,\dots,\theta^d_v)\in\T^d$ and
$\theta_e=\sum_{v\in e}\theta_v\in\T^d$. By Fourier inversion,
\begin{equation}\label{eq:fourier}
 \mathsf P=(2\pi)^{-d|V|}\int_{(\T^V)^d}\cI(\theta)\,d\theta,\qquad
 \cI(\theta)=\prod_{e}\hp_e(\theta_e)\cdot
 e^{-\ii\sum_{i\le d}k_i\sum_v\theta^i_v},
\end{equation}
where $\hp_e(t)=p^m_e+\sum_{i\le d}p^i_ee^{\ii t_i}$ for $t\in\T^d$. If
$e\in R(X)$ then $\hp_e=1$. The group $\Gamma^d$ of gauges acts
on $(\T^V)^d$ by translations. By \eqref{eq:gaugesum}, $\cI$ is invariant.

For vectors we put $\norm{t}^2=\sum_i\norm{t_i}^2$ for $t\in\T^d$,
$E(\theta)=\sum_iE(\theta^i)$ and $E_X(\theta)=\sum_iE_X(\theta^i)$. We say that
$\theta$ and $\theta'$ are close if $\theta^i$ and $\theta'^i$ are close for each
$i$. For real vectors, $|\cdot|$ is the Euclidean norm in $\R^d$, and
$\norm\xi^2=\sum_v|\xi_v|^2$, $\norm\xi_\infty=\max_v|\xi_v|$ for
$\xi\in(\R^V)^d$.

\subsection{A smooth minorant}

Let $e\notin R(X)$. With $t_m=0$ we have
$1-|\hp_e(t)|^2=h_e(t)$, where
\[
 h_e(t)=2\sum_{1\le i<j\le m}p^i_ep^j_e(1-\cos(t_i-t_j))\in[0,1].
\]
Let $\chi:\R\to[0,1]$ be a smooth function equal to $1$ on
$(-\infty,\frac14]$ and to $0$ on $[\frac12,\infty)$. Put
\[
 b(h)=\begin{cases}
  \chi(h)(-\log(1-h)-h)&0\le h<\tfrac12,\\
  0&\tfrac12\le h\le1.
 \end{cases}
\]
Thus $b$ is smooth even at the cutoff and we need no logarithm at $h=1$.
Define
\[
 \omega_e=\tfrac12(h_e+b(h_e))\ (e\notin R(X)),\qquad
 \omega_e=0\ (e\in R(X)),
\]
and $\Omega(\theta)=\sum_e\omega_e(\theta_e)$. Let $\bv_e$ be the symmetric matrix
$\diag(p^i_e)_{i\le d}-(p^i_ep^j_e)_{i,j\le d}$, which is $0$ if $e\in R(X)$.

\begin{lemma}\label[lemma]{lem:minorant}
Let $e\notin R(X)$. The function $\omega_e$ on $\T^d$ is even and has derivatives up to
order $4$ bounded by $C$. Moreover
\begin{equation}\label{eq:minorant}
 c\norm t^2\le\omega_e(t)\le C\norm t^2,\qquad
 |\hp_e(t)|\le e^{-\omega_e(t)},
\end{equation}
with equality in the last inequality if $|t|\le t_0$, for a constant $t_0>0$. The Hessian
matrix of $\omega_e$ at $0$ is $\bv_e$, and $\bv_e\ge c\,\mathrm{Id}$.
Consequently
\begin{equation}\label{eq:Omega}
 |\cI(\theta)|\le e^{-\Omega(\theta)},\qquad
 cE_X(\theta)\le\Omega(\theta)\le CE_X(\theta).
\end{equation}
\end{lemma}
\begin{proof}
Evenness, regularity and the formula for $h_e$ are clear. For
$0\le h_e<1$ the inequality $-\log(1-h_e)\ge h_e$ gives
$\frac12h_e\le\omega_e\le-\frac12\log(1-h_e)$, with equality on the right
if $h_e\le\frac14$. If $h_e=1$, then $\omega_e=\frac12$ and
$|\hp_e|=0$, so the bounds $\omega_e\ge h_e/2$ and
$|\hp_e|\le e^{-\omega_e}$ still hold. Also
$\frac12h_e(t)\ge p^m_e\sum_{i\le d}p^i_e(1-\cos t_i)\ge c\norm t^2$. The upper bound
$\omega_e\leq C\norm t^2$ follows from regularity, as $\omega_e$ is even and vanishes at $0$.
Near $0$, $\omega_e(t)=\frac12h_e(t)+O(|t|^4)$ and
$h_e(t)=\sum_{i<j}p^i_ep^j_e(t_i-t_j)^2+O(|t|^4)$. The quadratic form
here is $\sum_{i\le d}p^i_et_i^2-(\sum_{i\le d}p^i_et_i)^2$, the
variance of $t_i$ under $p_e$. It is at least
$p^m_e\sum_{i\le d}p^i_et_i^2$.
\end{proof}

\subsection{Quotient by the gauges}

Let $\cH^d=\cH\otimes\R^d$ be the space of $\xi\in(\R^V)^d$ with all $\xi^i\in\cH$.
Let $\mu$ be the Haar measure on the quotient group $(\T^V)^d/\Gamma^d$,
normalised so that the projection from $\cH^d$ (with Lebesgue
measure) to the quotient preserves measure locally. This is possible because $\cH$ is a
complement of the space of real gauges.

\begin{lemma}\label[lemma]{lem:quotient}
\begin{enumerate}
\item[(i)] There is $c_n\ge1$ such that
$\int_{(\T^V)^d}h\,d\theta=c_n\int h\,d\mu$ for every integrable $\Gamma^d$-invariant
function $h$.
\item[(ii)] Let $\cC,\cD\subset(\T^V)^d$ be measurable and $\cC$ be $\Gamma^d$-invariant. Suppose
that for each $\theta\in\cC$ there is $\gamma^*\in\Gamma^d$ such that
$\theta-\gamma^*-\gamma\in\cD$ for all $\gamma\in\Gamma^d$ with
$\norm{\gamma^i_v}\le\frac1n$ for all $i,v$. Then for every invariant $h\ge0$
\[
 \int_{\cC}h\,d\mu\le n^C\int_{\cC\cap\cD}h\,d\theta .
\]
\item[(iii)] Let $0<r\le1$ and let $h\ge0$ be a function on $(\R^V)^d$ that is invariant under
translation by real gauges. Then
\[
 \int_{\xi\in(\R^V)^d,\ \norm\xi_\infty\le r}h(\xi)\,d\xi
 \le n^C\int_{\xi\in\cH^d,\ \norm\xi_\infty\le10r}h(\xi)\,d\xi .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(i) It is enough to treat $d=1$. The formula holds for some $c_n$ by invariance. For Steiner
triple systems $c_n=|\Gamma|=3$. For Latin squares fix a row and a
column and let $\T^{V}_0$ be the set of phases that vanish at these two
letters. Each $\theta$ is uniquely the sum of a gauge and an element of
$\T^V_0$. So $\int_{\T^V}h=(2\pi)^2\int_{\T^V_0}h$. The projection
from $\T^V_0$ to the quotient is locally, in terms of $\cH$, the
orthogonal projection of a coordinate subspace onto $\cH$, because $\cH$ is the
orthogonal complement of the real gauges. It does not increase
volume. So $\int h\,d\mu\le\int_{\T^V_0}h$ for $h\ge0$, and
$c_n\ge(2\pi)^2$.

(ii) We have $\int_{(\T^V)^d}h\,d\theta=\int\int h(\theta+\gamma)\,
d\gamma\,d\mu(\theta)$, where $d\gamma$ is the Haar measure of total mass
$c_n$ on $\Gamma^d$. The gauges with $\norm{\gamma^i_v}\le\frac1n$
have mass at least $c_n\cdot cn^{-2d}\ge cn^{-2d}$. Apply this to
$h\bOne_{\cC\cap\cD}$.

(iii) Write $\xi=\xi'+\gamma$ with $\xi'\in\cH^d$ and $\gamma$ a real
gauge. For Latin squares, the values of $\gamma$ on the three types are the
averages of $\xi$ on these types minus the mean of the three averages. So
$\norm\gamma_\infty\le2r$ and $\norm{\xi'}_\infty\le3r$. The possible $\gamma$ lie in a ball of radius
$2r\sqrt{3n}$ in dimension $2d$, whose volume is at most $n^C$. For Steiner triple systems
$\gamma=0$.
\end{proof}

\subsection{The quadratic form}

Let
\[
 Q(\xi)=\sum_{e}\bv_e(\xi_e,\xi_e)\qquad(\xi\in(\R^V)^d).
\]
It is invariant under real gauges. By \cref{lem:quad}(i),(iii) and
\cref{lem:minorant},
\begin{equation}\label{eq:Qbounds}
 cn\norm\xi^2\le Q(\xi)\ (\xi\in\cH^d),\qquad Q(\xi)\le Cn\norm\xi^2\
 (\xi\in(\R^V)^d).
\end{equation}
For the lower bound note that
$\sum_{e\notin R(X)}|\xi_e|^2\ge(q-3|X|)\norm\xi^2$ on $\cH^d$. Let
\[
 Z=\int_{\cH^d}e^{-Q(\xi)/2}\,d\xi,\qquad e^{-Cn\ell}\le Z\le1 .
\]
From now on $\Prob$ and $\E$ refer to a random $\xi\in\cH^d$ with density
$e^{-Q/2}/Z$, unless stated otherwise. For $e,f\notin R(X)$ let
$\sigma_{ef}=\E\,\xi_e\xi_f^\top\in\R^{d\times d}$. Let $\sigma=(\sigma_{ef})$ be the
corresponding operator on $(\R^d)^{\cS\setminus R(X)}$. We fix the box size
\begin{equation}\label{eq:s}
 s=\ell^2n^{-1/2}.
\end{equation}

We use two standard facts about a standard Gaussian vector $x$ in $\R^N$ and a
polynomial $P$ of degree at most $j$ in $x$, where $j\ge1$.
Hypercontractivity gives
\begin{equation}\label{eq:hyper}
 \big(\E|P|^r\big)^{1/r}\le(r-1)^{j/2}\big(\E P^2\big)^{1/2}
 \qquad(r\ge2).
\end{equation}
It follows from~\cite[Theorem~11.23 and Proposition~11.37]{ODonnell}, by writing $P$ as the
image of a polynomial under the noise operator with parameter $(r-1)^{-1/2}$. Applying this to $P-\E P$ and using Markov's inequality gives
\begin{equation}\label{eq:tail}
 \Prob\big(|P-\E P|>t\,(\Var P)^{1/2}\big)\le Ce^{-ct^{2/j}}\qquad(t\geq0),
\end{equation}
with $C,c$ depending on $j$. Indeed, if $\Var P>0$ and $t\ge2$,
take $r=1+(t/2)^{2/j}$ to get $2^{-r}$. Increase $C$ for $0\le t<2$.
If $\Var P=0$ the event has probability zero for every $t$.
The second fact is the Poincar\'e inequality
\begin{equation}\label{eq:poincare}
 \Var P\le\E|\nabla P|^2 .
\end{equation}
It follows from the decomposition $P=\sum_iP_i$ into eigenfunctions of
the operator $\cL=\sum_a(\partial_a^2-x_a\partial_a)$. Here $\cL P_i=-iP_i$, the $P_i$ are orthogonal, and
\begin{equation}\label{eq:parts}
 \E\,\ip{\nabla P}{\nabla h}=-\E\,(\cL P)h
\end{equation}
for polynomials $P$ and for smooth $h$ whose derivatives have at most polynomial
growth. So $\E|\nabla P|^2=\sum_ii\,\E P_i^2\ge\sum_{i\ge1}\E P_i^2$.

We apply this to $\xi$, written as a linear image of a standard Gaussian vector $x$
in $\R^{\dim\cH^d}$. Write $\xi_e=A_ex$ with a matrix $A_e$ for $e\notin R(X)$. Then
$A_eA_f^\top =\sigma_{ef}$, and for vectors $u_e\in\R^d$
\begin{equation}\label{eq:gradnorm}
 \Big|\sum_eA_e^\top u_e\Big|^2=\sum_{e,f}\ip{u_e}{\sigma_{ef}u_f}
 \le\norm\sigma_{\op}\sum_e|u_e|^2 .
\end{equation}

\newpage
\begin{lemma}\label[lemma]{lem:gauss}
Sums are over $e\notin R(X)$. For each such $e$ let
$b_e$, $\tau_e$ and $\eta_e$ be symmetric multilinear forms on $\R^d$ of degree $2$,
$3$ and $4$ with $|\tau_e|,|\eta_e|\le C$.
\begin{enumerate}
\item[(a)] $\E|\xi_v|^2\le\frac Cn$, $|\sigma_{ef}|\le\frac Cn$,
$\norm\sigma_{\op}\le C$, $\tr(\sigma^2)\le Cn$ and
$\Prob(\norm\xi_\infty>s)\le e^{-c\ell^4}$.
\item[(b)] $P_2=\sum_eb_e(\xi_e,\xi_e)$ satisfies
$\Var P_2\le\frac Cn\sum_e|b_e|^2$.
\item[(c)] $P_4=\sum_e\eta_e(\xi_e,\xi_e,\xi_e,\xi_e)$ satisfies
$|\E P_4|\le C$ and $\Var P_4\le\frac Cn$.
\item[(d)] If a polynomial $P$ of degree at most $4$ in $\xi$ has
$\Var P\le\ell^5/n$, then
$\Prob(|P-\E P|>n^{-1/8})\le e^{-n^{0.1}}$.
\item[(e)] For every constant $C'$ there is a constant $C''$ such that
\[
 \int_{\xi\in\cH^d,\ \norm\xi_\infty\le s}
 e^{-Q(\xi)/2+C'\sum_e|\xi_e|^4}d\xi\le C''Z.
\]
\item[(f)] $P_3=\sum_e\tau_e(\xi_e,\xi_e,\xi_e)$ satisfies
$\Var P_3\le C$ and
\[
 \E e^{-\ii P_3/6}=e^{-\Var(P_3)/72}+O(n^{-1/2}).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \eqref{eq:Qbounds} the covariance matrix of $\xi$ is at most
$\frac1{cn}\mathrm{Id}$. This gives the first two bounds. The operator $\sigma$ is
the image of this covariance matrix under $\xi\mapsto(\xi_e)_e$, whose squared norm
is at most $3\rho$. So $\norm\sigma_{\op}\le C$. The rank of $\sigma$ is at
most $3dn$, so $\tr(\sigma^2)\le Cn$. The last bound is the Gaussian tail and a union
bound over $v$, since $ns^2=\ell^4$.

(b) Here $\nabla P_2=2\sum_eA_e^\top b_e(\xi_e,\cdot)$. By
\eqref{eq:gradnorm}, $\E|\nabla P_2|^2\le C\sum_e|b_e|^2\,\E|\xi_e|^2$. Use
\eqref{eq:poincare} and (a).

(c) We have $\E|\xi_e|^4\le Cn^{-2}$, so $|\E P_4|\le C$. As in (b),
$\E|\nabla P_4|^2\le C\sum_e\E|\xi_e|^6\le Cn^2n^{-3}$.

(d) If $\Var P=0$ the probability is zero. Otherwise apply \eqref{eq:tail} with $j=4$ and
$t=n^{-1/8}(\Var P)^{-1/2}\ge n^{3/8}\ell^{-5/2}$. Then
$t^{1/2}\ge n^{0.15}$.

(e) If $\norm\xi_\infty\le s$, then
$\sum_e|\xi_e|^4\le n^2(3s)^4=81\ell^8$. By (c) and (d), applied to
$\sum_e|\xi_e|^4$, this sum is at most $C$ outside an event of
probability $e^{-n^{0.1}}$. So the integral is at most
$Z(e^{C}+e^{C\ell^8-n^{0.1}})$.

(f) As in (b), $\E|\nabla P_3|^2\le C\sum_e\E|\xi_e|^4\le C$. So
$\Var P_3\le C$. We split $P_3=H_1+H_3$, where
\[
 H_1=\sum_e\ip{l_e}{\xi_e},\qquad \ip{l_e}{t}=3\sum_{a,b\le d}(\sigma_{ee})_{ab}\,
 \tau_e(\epsilon_a,\epsilon_b,t),
\]
and $(\epsilon_a)$ is the standard basis of $\R^d$. The Laplacian of
$\tau_e(\xi_e,\xi_e,\xi_e)$ in $x$ is $2\ip{l_e}{\xi_e}$. Hence
$\cL P_3=2H_1-3P_3$, $\cL H_1=-H_1$, and so
$\cL H_3=-3H_3$. Let $\phi(y)=\E e^{\ii yP_3}$. By \eqref{eq:parts},
\begin{align*}
 \phi'(y)&=\ii\,\E(H_1+H_3)e^{\ii yP_3}
 =\ii\,\E\ip{\nabla(H_1+\tfrac13H_3)}{\nabla e^{\ii yP_3}}
 =-y\,\E\big[\mathcal G e^{\ii yP_3}\big],\\
 \mathcal G&=\ip{\nabla H_1+\tfrac13\nabla H_3}{\nabla H_1+\nabla H_3}.
\end{align*}
The same computation with $P_3$ in place of $e^{\ii yP_3}$ gives
$\E\mathcal G=\E P_3^2=\Var P_3$. Here $\E P_3=0$, since $P_3$ is odd. So
$\phi'(y)=-y\Var(P_3)\phi(y)+O(|y|(\Var\mathcal G)^{1/2})$. Since
$\phi(0)=1$, integrating this linear equation we get
\[
 \big|\phi(y)-e^{-y^2\Var(P_3)/2}\big|\le\tfrac{y^2}2(\Var\mathcal G)^{1/2}.
\]
With $y=-\frac16$, it remains to show that
$\Var\mathcal G\le\frac Cn$. We have
\[
 \mathcal G=|\nabla H_1|^2+\tfrac43\ip{\nabla H_1}{\nabla H_3}+\tfrac13|\nabla H_3|^2 .
\]
Here $\nabla H_1=\sum_eA_e^\top l_e$ is constant, and $|l_e|\le\frac Cn$. Also
$\nabla H_3=3\sum_eA_e^\top y_e$, where $y_e\in\R^d$ is defined by
\[
 \ip{y_e}{t}=\tau_e(\xi_e,\xi_e,t)-\tfrac13\ip{l_e}t .
\]
Note that $\E y_e=0$.

\emph{The second term.} We have
$\ip{\nabla H_1}{\nabla H_3}=3\sum_f\ip{(\sigma l)_f}{y_f}$. Up to a constant this
is a form as in (b), with $|b_f|\le C|(\sigma l)_f|$. Its variance is
at most $\frac Cn\norm{\sigma l}^2\le\frac Cn\sum_e|l_e|^2\le\frac Cn$.

\emph{The third term.} We have $|\nabla H_3|^2=9\ip y{\sigma y}$ with $y=(y_e)$. By the
chain rule,
\[
 \nabla\ip y{\sigma y}=4\sum_eA_e^\top r_e,\qquad
 \ip{r_e}{t}=\tau_e(\xi_e,(\sigma y)_e,t).
\]
By \eqref{eq:gradnorm}, the Cauchy--Schwarz inequality and \eqref{eq:hyper} with
$r=4$,
\[
 \E|\nabla\ip y{\sigma y}|^2\le C\sum_e\E|\xi_e|^2|(\sigma y)_e|^2
 \le\frac Cn\sum_e\E|(\sigma y)_e|^2=\frac Cn\,\E\norm{\sigma y}^2 .
\]
Let $\cK_y$ be the covariance operator of $y$. If $(u_e)$ is a unit vector, then $\sum_e\ip{u_e}{y_e}$ is, up to
a constant, a form as in (b) with $|b_e|\le C|u_e|$, so its variance is at most
$\frac Cn$. Hence $\norm{\cK_y}_{\op}\le\frac Cn$, and
$\E\norm{\sigma y}^2=\tr(\sigma\cK_y\sigma)\le\frac Cn\tr(\sigma^2)\le C$.
By \eqref{eq:poincare}, $\Var\ip y{\sigma y}\le\frac Cn$. This proves
$\Var\mathcal G\le\frac Cn$.
\end{proof}

\subsection{The variance on a typical cell}

Let $\bv_0=\diag(\kappa_i)_{i\le d}-(\kappa_i\kappa_j)_{i,j\le d}$. By
\eqref{eq:prange}, $\bv_0\geq c\,\mathrm{Id}$ and $\bv_e=\bv_0+O(\zeta)$ for $e\in G$.

\begin{lemma}\label[lemma]{lem:typical}
Let $\varsigma_n=\frac1n(3-\frac2n)$ for Latin squares and
$\varsigma_n=\frac1q(3-\frac9{q+n})$ for Steiner triple systems. Then for every
$f\in G$
\[
 \sigma_{ff}=\varsigma_n\bv_0^{-1}+O\Big(\frac\zeta n\Big).
\]
\end{lemma}
\begin{proof}
Let $\cQ$ and $\cQ_0$ be the symmetric operators on $\cH^d$ such that
$\ip\xi{\cQ\xi}=Q(\xi)$ and
$\ip\xi{\cQ_0\xi}=\sum_{e\in\cS}\bv_0(\xi_e,\xi_e)$. By \cref{lem:quad}(i),
$\cQ_0$ is the tensor product of $q\,\mathrm{Id}+a\bOne\bOne^\top$ on $\cH$ and
$\bv_0$ on $\R^d$. The vector $\bOne\in\R^V$ lies in $\cH$, and so does the indicator vector
$\bOne_f$ of $f$. A direct computation gives
\[
 (q\,\mathrm{Id}+a\bOne\bOne^\top)^{-1}\bOne_f=
 \begin{cases}
 \frac1n(\bOne_f-\frac2{3n}\bOne)&\text{for Latin squares},\\[2pt]
 \frac1q(\bOne_f-\frac3{q+n}\bOne)&\text{for Steiner triple systems},
 \end{cases}
\]
and the scalar product of this vector with $\bOne_f$ is $\varsigma_n$. Let $u,u'\in\R^d$ be
unit vectors, $y=\cQ_0^{-1}(\bOne_f\otimes u)$ and
$z=\cQ^{-1}(\bOne_f\otimes u')$. Then
\[
 \ip u{\sigma_{ff}u'}=\ip{\bOne_f\otimes u}{z},\qquad
 \varsigma_n\ip u{\bv_0^{-1}u'}=\ip{y}{\bOne_f\otimes u'},
\]
and the difference is
\[
 \ip{\cQ_0y}z-\ip y{\cQ z}=\sum_{e\in\cS}(\bv_0-\bv_e)(y_e,z_e).
\]
By \eqref{eq:Qbounds}, $\norm y,\norm z\le\frac Cn$. By the formula above,
$|y_v|\le Cn^{-2}$ for $v\notin f$. We split the sum into three parts.
\begin{itemize}
\item \emph{Cells $e\in G$.} The part is at most
$C\zeta(\sum_e|y_e|^2)^{1/2}(\sum_e|z_e|^2)^{1/2}\le C\zeta
n\norm y\norm z\le\frac{C\zeta}n$.
\item \emph{Cells $e\notin G$ without letters in $X$.} Each letter lies in
at most $\zeta n$ of them. So the sums of $|y_e|^2$ and $|z_e|^2$
over these cells are at most $3\zeta n\norm y^2$ and $3\zeta n\norm z^2$, and
the bound is the same.
\item \emph{Cells with a letter in $X$.} Since $f\cap X=\varnothing$, we have
$|y_v|\le Cn^{-2}$ for $v\in X$. A letter outside $X$ lies in at most
$|X|$ of these cells. So the sum of $|y_e|^2$ over these cells is at most
$C(|X|\,n\cdot n^{-4}+|X|\,\norm y^2)\le C|X|n^{-2}$. Also
$\sum_e|z_e|^2\le Cn\norm z^2\le\frac Cn$. The part is at most
$C|X|^{1/2}n^{-3/2}\le\frac\zeta n$.\qedhere
\end{itemize}
\end{proof}

\section{Contribution of each class}\label{sec:classes}

\subsection{Classes and minimisers}\label{sec:min}

Let $K_0$ be a large constant and
\[
 \Theta=\{\theta\in(\T^V)^d:E_X(\theta)\le K_0n\ell\}.
\]
By \eqref{eq:Omega}, $|\cI|\le e^{-\Omega}\le e^{-cK_0n\ell}$ outside $\Theta$.
By \cref{lem:quotient}(i) the total mass of $\mu$ is at most
$(2\pi)^{d|V|}$. Since $Z\ge e^{-Cn\ell}$, where $C$ does not depend on $K_0$, we
can fix $K_0$ such that
\begin{equation}\label{eq:outside}
 \int_{\Theta^c}|\cI|\,d\mu\le\int_{\Theta^c}e^{-\Omega}\,d\mu
 \le e^{-n\ell}Z .
\end{equation}

Energies in $\Theta$ are at most $K_0n\ell+d\pi^2|X|^2\leq2K_0n\ell$. So closeness is an
equivalence relation on $\Theta$. By \cref{lem:packing}(ii), applied to
each component, there are at most $e^{C\ell^2}$ classes. Each class is
$\Gamma^d$-invariant.

Fix a class $\cC$ and $\theta_*\in\cC$. For the class of $0$ take
$\theta_*=0$. For $\theta,\theta'\in(\T^V)^d$ let
\[
 \operatorname{dist}_\Gamma(\theta,\theta')^2=\min_{\gamma\in\Gamma^d}
 \sum_v\norm{\theta_v-\theta'_v-\gamma_v}^2 .
\]
Let $c_2>0$ be a small constant, and let $u$ be a point of
$\{\theta:\operatorname{dist}_\Gamma(\theta,\theta_*)^2\le c_2n\}$ where $\Omega$ is
minimal. For the class of $0$ take $u=0$. We have
$\Omega(u)\le\Omega(\theta_*)\le Cn\ell$, so $E_X(u)\le Cn\ell$ by \eqref{eq:Omega}, and
$E(u-\theta_*)\le Cn\ell$. If $c_2$ is small, the means of each component of $u-\theta_*$ have
modulus at least $\frac12$. So $u$ is close to $\theta_*$, and
$\operatorname{dist}_\Gamma(u,\theta_*)^2\le C\ell$ by \cref{lem:closefar}. In the same way,
\begin{equation}\label{eq:C3}
 \operatorname{dist}_\Gamma(\theta,u)^2\le C_3\ell\qquad(\theta\in\cC).
\end{equation}
For $v\in V$ and $t\in\T^d$ let $t\bOne_v$ be the vector equal to $t$ at $v$ and
$0$ elsewhere. The point $u+t\bOne_v$ is still in the domain of the minimisation. Hence
\begin{equation}\label{eq:min}
 \Omega(u+t\bOne_v)\ge\Omega(u)\quad(v\in V,\ t\in\T^d),\qquad
 \nabla\Omega(u)=0 .
\end{equation}
For every cell $e$ let $\delta_e\in(-\pi,\pi]^d$ represent $u_e$.
On $R(X)$ the function $\omega_e$ and all its derivatives vanish. The second
part of \eqref{eq:min} says that
\begin{equation}\label{eq:critical}
 \sum_{e\ni v,\,e\notin R(X)}\nabla\omega_e(\delta_e)=0\qquad(v\in V).
\end{equation}

Let $\cB_u=\{u+\xi:\xi\in\cH^d,\norm\xi_\infty\le s\}$ with $s$ as in
\eqref{eq:s}. The projection of $\cB_u$ to $(\T^V)^d/\Gamma^d$ is injective. Indeed, if two
points have the same image, the difference of the corresponding $\xi$ is a small real
vector that is a gauge modulo $2\pi$, so it is a real gauge, and it lies in $\cH^d$, so it is
$0$. We also write $\cB_u$ for the image and for its full preimage. Thus
$\int_{\cB_u}h\,d\mu=\int_{\xi\in\cH^d,\norm\xi_\infty\le s}h(u+\xi)\,d\xi$
for invariant $h$.

\begin{lemma}\label[lemma]{lem:box}
If $\xi\in(\R^V)^d$ and $e\notin R(X)$, then
\[
 \omega_e(\delta_e+\xi_e)\ge\omega_e(\delta_e)+
 \ip{\nabla\omega_e(\delta_e)}{\xi_e}+\tfrac12\bv_e(\xi_e,\xi_e)
 -C\big(|\delta_e|^2|\xi_e|^2+|\xi_e|^4\big).
\]
If $\norm\xi_\infty\le s$, then
$\Omega(u+\xi)\ge\Omega(u)+\frac12Q(\xi)-C\sum_e|\xi_e|^4-Cs^2E_X(u)$. Moreover
\[
 \int_{\cB_u}e^{-\Omega}\,d\mu\le CZe^{-\Omega(u)/2}.
\]
\end{lemma}
\begin{proof}
Since $\omega_e$ is even with bounded derivatives up to order $4$, we have
$|\nabla^2\omega_e(\delta)-\bv_e|\le C|\delta|^2$ and
$|\nabla^3\omega_e(\delta)|\le C|\delta|$. The first claim follows
from Taylor's formula and
$|\delta||\xi|^3\le|\delta|^2|\xi|^2+|\xi|^4$. Summing over $e$, the
linear terms give $\sum_v\ip{\xi_v}{\sum_{e\ni v}\nabla\omega_e(\delta_e)}=0$
by \eqref{eq:critical}. This proves the second claim, as $|\xi_e|\le3s$. Since
$s^2\to0$ and $E_X(u)\le C\Omega(u)$, the last term is at most
$\frac12\Omega(u)$. The third claim follows from \cref{lem:gauss}(e).
\end{proof}

\subsection{Upper bounds}

Let $\eps_2>0$ be a small constant, to be chosen later, and let
\[
 Y=\Big\{v\in V:\sum_{e\ni v,\,e\notin R(X)}|\delta_e|^2\ge\eps_2n\Big\}.
\]
We call these letters \emph{heavy}. Since $E_X(u)\le Cn\ell$, we have $|Y|\le C\ell$.

\begin{proposition}\label[proposition]{prop:upper}
The following estimates hold uniformly over the classes.
\begin{enumerate}
\item[(i)] If $Y=\varnothing$, then
$\int_{\cC\setminus\cB_u}e^{-\Omega}\,d\mu\le e^{-c\ell^4}Z$.
\item[(ii)] If $Y\ne\varnothing$, then
$\int_{\cC}e^{-\Omega}\,d\mu\le e^{-cn}Z$.
\end{enumerate}
\end{proposition}

We first pass to integrals over all of $(\T^V)^d$. Every element of $(\T^V)^d$
is $u+\xi$ for a unique $\xi$ with $\xi_v\in(-\pi,\pi]^d$ for all $v$. Let
\[
 \cD=\big\{u+\xi:\xi_v\in(-\pi,\pi]^d,\ \norm\xi^2\le C_4\ell\big\},
 \qquad C_4=3C_3 .
\]
By \eqref{eq:C3}, the hypothesis of \cref{lem:quotient}(ii) holds for $\cC$ and
$\cD$. Indeed, if $\gamma^*$ attains the minimum in $\operatorname{dist}_\Gamma(\theta,u)$ and
$\norm{\gamma^i_v}\le\frac1n$, then
$\sum_v\norm{\theta_v-u_v-\gamma^*_v-\gamma_v}^2\le2C_3\ell+\frac{6d}n\le C_4\ell$.
The same holds with $\cC\setminus\cB_u$ in place of $\cC$. If
$u+\xi\in\cD\setminus\cB_u$, then $\norm\xi_\infty>s':=\frac s{10}$. Otherwise
the projection of $\xi$ to $\cH^d$ would have norm $\norm\cdot_\infty$ at most
$3s'$, as in the proof of \cref{lem:quotient}(iii), and $u+\xi$ would belong to $\cB_u$. Therefore
\begin{align}
 \int_{\cC\setminus\cB_u}e^{-\Omega}\,d\mu&\le n^C\int_{\norm\xi^2\le
 C_4\ell,\ \norm\xi_\infty>s'}e^{-\Omega(u+\xi)}\,d\xi,\label{eq:toD1}\\
 \int_{\cC}e^{-\Omega}\,d\mu&\le n^C\int_{\norm\xi^2\le
 C_4\ell}e^{-\Omega(u+\xi)}\,d\xi.\label{eq:toD2}
\end{align}
Here and below all $\xi_v$ are restricted to $(-\pi,\pi]^d$.

Let $\sO$ be the set of cells $e\notin R(X)$ without heavy letters, and
let $V^\circ=V\setminus Y$. For $\xi\in(\R^{V^\circ})^d$ let
\[
 \Omo(\xi)=\sum_{e\in\sO}\omega_e(\delta_e+\xi_e).
\]
If $Y=\varnothing$ then $\Omo(\xi)=\Omega(u+\xi)$.

\begin{lemma}\label[lemma]{lem:outsidebox}
With $\xi_v\in(-\pi,\pi]^d$ throughout, for sufficiently small $\eps_2>0$ we have
\[
 \int_{\xi\in(\R^{V^\circ})^d,\ \norm\xi^2\le C_4\ell,\ \norm\xi_\infty>s'}
 e^{-\Omo(\xi)}\,d\xi\le e^{-c\ell^4}
 \int_{\xi\in(\R^{V^\circ})^d,\ \norm\xi_\infty\le s'}e^{-\Omo(\xi)}\,d\xi .
\]
\end{lemma}
\begin{proof}
Fix a constant $t_1\in(0,1)$ such that
$\nabla^2\omega_e(t)\ge\frac12\bv_e$ for all $e\notin R(X)$ and $|t|\le5t_1$. The constant $\eps_2$ will be
small in terms of $t_1$. Let $\xi$ be in the domain of the first integral, and
\[
 \Vbig=\{v:|\xi_v|>t_1\},\qquad\Vmid=\{v:s'<|\xi_v|\le t_1\},\qquad
 V'=\Vbig\cup\Vmid\ne\varnothing .
\]
Since $\norm\xi^2\le C_4\ell$ and $ns'^2=\ell^4/100$, we have
$|\Vbig|\le C\ell$ and $|\Vmid|\le Cn\ell^{-3}$, where $C$ may depend on
$t_1$. Let $\widehat\xi$ be any vector with $\widehat\xi_v=\xi_v$ for
$v\notin V'$ and $|\widehat\xi_v|\le n^{-1/2}$ for $v\in V'$. We claim that
\begin{equation}\label{eq:gain}
 \Omo(\xi)\ge\Omo(\widehat\xi)+c\,\ell^4|V'| .
\end{equation}

\emph{Large coordinates.} Let $\xi^1$ be equal to $\widehat\xi$ on
$\Vbig$ and to $\xi$ elsewhere. Let $v\in\Vbig$. For $e\ni v$ we have
$\norm{\xi_v}^2\le3(\norm{\delta_e+\xi_e}^2+|\delta_e|^2+|\xi_e-\xi_v|^2)$,
and $\norm{\xi_v}=|\xi_v|>t_1$. The star of $v$ contains at least $\rho-|X|-|Y|$ cells
of $\sO$. By \cref{lem:quad}(iii), and since $v$ is not heavy,
\[
 \sum_{e\ni v,\,e\in\sO}\norm{\delta_e+\xi_e}^2\ge
 \tfrac13(\rho-|X|-|Y|)t_1^2-\eps_2n-2C_4\ell\ge\frac{nt_1^2}{20}
\]
if $\eps_2\le t_1^2/40$. On the other hand
\[
 \sum_{e\ni v,\,e\in\sO}\norm{\delta_e+\xi^1_e}^2\le
 3\Big(\eps_2n+\rho n^{-1}+2\norm{\xi^1}^2\Big)\le4\eps_2n .
\]
Only cells containing a letter of $\Vbig$ change, and each of them has
at most three such letters. So by \eqref{eq:minorant}
\[
 \Omo(\xi)-\Omo(\xi^1)\ge|\Vbig|\Big(\frac c3\cdot\frac{nt_1^2}{20}
 -4C\eps_2n\Big)\ge c'n|\Vbig| ,
\]
for $\eps_2$ small.

\emph{Medium coordinates.} Let $\xi^0$ be equal to $0$ on $\Vmid$ and to
$\xi^1$ elsewhere. Then $\norm{\xi^0}_\infty\le s'$. For $y\in(\R^{V^\circ})^d$ supported on $\Vmid$ with
$\norm y_\infty\le t_1$, consider $h(y)=\Omo(\xi^0+y)$. The second
derivative of $h$ at such a point $y$ in the direction of a vector $y'$ supported on
$\Vmid$ is $\sum_{e\in\sO}\nabla^2\omega_e(\delta_e+\xi^0_e+y_e)(y'_e,y'_e)$. If
$|\delta_e|\le t_1$, the term is at least $c|y'_e|^2$. For $v\in V^\circ$ the star of $v$ contains at most
$\eps_2n/t_1^2$ cells of $\sO$ with $|\delta_e|>t_1$. Their terms are at
least $-C|y'_e|^2$. At most $|X|+|Y|$ cells of this star lie outside
$\sO$. These stars suffice since $y'$ is supported on $\Vmid\subset V^\circ$. By \cref{lem:quad}(ii) the second
derivative is at least
\[
 c\,(q-2|\Vmid|)\norm{y'}^2-C\Big(\frac{\eps_2n}{t_1^2}+|X|+|Y|\Big)
 \norm{y'}^2\ge c'n\norm{y'}^2
\]
for $\eps_2$ small. It is clearly at most $Cn\norm{y'}^2$.

Next, let $v\in\Vmid$. By \eqref{eq:critical}, and since at most $|Y|$
cells contain $v$ and a heavy letter,
$|\sum_{e\ni v,e\in\sO}\nabla\omega_e(\delta_e)|\le C|Y|\le C\ell$. As
$\xi^0_v=0$, \cref{lem:quad}(iii) gives $\sum_{e\ni v}|\xi^0_e|\le(2\rho)^{1/2}\norm{\xi^0}\le
C\sqrt{n\ell}$. So the gradient of $h$ at $0$ has size at most
$C\sqrt{n\ell}$ at each $v\in\Vmid$. Taylor's formula gives
\[
 \sum_{v\in\Vmid}\big(c'n|y_v|^2-C\sqrt{n\ell}\,|y_v|\big)\le h(y)-h(0)\le
 \sum_{v\in\Vmid}\big(Cn|y_v|^2+C\sqrt{n\ell}\,|y_v|\big)
\]
with new constants. If $|y_v|>s'$ for all $v\in\Vmid$, the left side is at
least $c\ell^4|\Vmid|$, because $ns'^2=\ell^4/100$ and
$\sqrt{n\ell}\,s'=\ell^{5/2}/10$. If $|y_v|\le n^{-1/2}$, the right side is at
most $C\sqrt\ell\,|\Vmid|$. We apply this to the restrictions of $\xi$ and of
$\widehat\xi$ to $\Vmid$, and obtain
$\Omo(\xi^1)-\Omo(\widehat\xi)\ge c\ell^4|\Vmid|$. This proves \eqref{eq:gain}.

\emph{Integration.} Note that $\norm{\widehat\xi}_\infty\le s'$. Fix the set $V'$ and average \eqref{eq:gain} over
all choices of $(\widehat\xi_v)_{v\in V'}$. The volume of these choices is
$(cn^{-d/2})^{|V'|}$, and the volume of the $(\xi_v)_{v\in V'}$ is at most
$(2\pi)^{d|V'|}$. So the part of the first integral with this set $V'$ is at most
\[
 \big(Cn^{d/2}e^{-c\ell^4}\big)^{|V'|}
 \int_{\norm{\widehat\xi}_\infty\le s'}e^{-\Omo(\widehat\xi)}\,d\widehat\xi .
\]
There are at most $(3n)^j$ sets $V'$ of size $j$. Summing over $j\ge1$ gives
the claim.
\end{proof}

\begin{proof}[Proof of \cref{prop:upper}]
(i) If $Y=\varnothing$, combine \eqref{eq:toD1}, \cref{lem:outsidebox} and
\cref{lem:quotient}(iii) with $r=s'$ and $h(\xi)=e^{-\Omega(u+\xi)}$. The
integral is at most $n^Ce^{-c\ell^4}\int_{\cB_u}e^{-\Omega}\,d\mu$. Now use
\cref{lem:box}.

(ii) Let $v\in Y$ and $\norm\xi^2\le C_4\ell$. By \cref{lem:quad}(iii),
\eqref{eq:min} and \eqref{eq:minorant},
\begin{align*}
 \sum_{e\ni v}\omega_e(\delta_e+\xi_e)
 &\ge\sum_{e\ni v}\omega_e(\delta_e+\xi_v)-C\sum_{e\ni v}|\xi_e-\xi_v|\\
 &\ge\sum_{e\ni v}\omega_e(\delta_e)-C\sqrt{n\ell}\ge c\,\eps_2n-C\sqrt{n\ell}.
\end{align*}
So the cells that contain a heavy letter contribute at least $cn$ to
$\Omega(u+\xi)$, and
$\Omega(u+\xi)\ge cn+\Omo(\xi^\circ)$, where $\xi^\circ$ is the restriction of $\xi$ to $V^\circ$. The
coordinates $\xi_v$, $v\in Y$, lie in a set of volume $(2\pi)^{d|Y|}=e^{O(\ell)}$. By
\eqref{eq:toD2} and \cref{lem:outsidebox},
\begin{equation}\label{eq:heavy}
 \int_{\cC}e^{-\Omega}\,d\mu\le e^{-cn}
 \int_{\xi\in(\R^{V^\circ})^d,\ \norm\xi_\infty\le s'}e^{-\Omo(\xi)}\,d\xi .
\end{equation}
Let $Q^\circ(\xi)=\sum_{e\in\sO}\bv_e(\xi_e,\xi_e)$. By the first claim of
\cref{lem:box}, for $\norm\xi_\infty\le s'$,
\[
 \Omo(\xi)\ge\tfrac12Q^\circ(\xi)-\sum_{v\in V^\circ}|\xi_v|\,C|Y|
 -Cs^2E_X(u)-Cn^2s^4\ge\tfrac12Q^\circ(\xi)-n^{0.6}.
\]
Here we used the bound $C|Y|$ on the gradient, proved above, and
$n\cdot s\cdot\ell=\ell^3n^{1/2}$. Extend $\xi$ to $V$ by arbitrary values
$|\xi_v|\le\frac1n$ for $v\in Y$. At most $\rho|Y|$ cells contain a heavy
letter, so $Q(\xi)\le Q^\circ(\xi)+C|Y|ns^2\le Q^\circ(\xi)+C\ell^5$. Hence the integral in
\eqref{eq:heavy} is at most
\[
 e^{n^{0.6}+C\ell^5}(Cn)^{d|Y|}\int_{\xi\in(\R^V)^d,\ \norm\xi_\infty\le s'}
 e^{-Q(\xi)/2}\,d\xi\le e^{2n^{0.6}}Z ,
\]
by \cref{lem:quotient}(iii). This proves (ii).
\end{proof}

\subsection{Classes of low energy}

\begin{proposition}\label[proposition]{prop:low}
There is a complex number $\mathcal J$, depending on $n$, $\cS$ and
$p^1,\dots,p^m$ but not on the class, with $\Real\mathcal J\ge cZ$, such
that
\[
 \int_{\cB_u}\cI\,d\mu=e^{-\Omega(u)}\big(\mathcal J+o(Z)\big)
\]
uniformly over all classes with $E_X(u)\le T$.
\end{proposition}
\begin{proof}
Let $E_X(u)\le T$. By \cref{prop:prob}(b) applied to the components
$u^i$, we have $|\delta_e|\le C\ell^{-6}$ for all $e\notin R(X)$. For
$|t|\le t_0$, with $t_0$ small, put
\[
 L_e(t)=\log\hp_e(t)-\ii\ip{p_e}t,\qquad p_e=(p^1_e,\dots,p^d_e).
\]
This is the logarithm of the characteristic function of a centred
random vector with covariance matrix $\bv_e$. So
\begin{equation}\label{eq:Le}
 L_e(t)=-\tfrac12\bv_e(t,t)-\tfrac\ii6\tau_e(t,t,t)+\eta_e(t,t,t,t)
 +O(|t|^5),
\end{equation}
where $\tau_e$ and $24\eta_e$ are the cumulants of order $3$ and $4$, which are
bounded real symmetric forms. By \cref{lem:minorant}, $\Real L_e=-\omega_e$
near $0$.

Let $\xi\in\cH^d$ with $\norm\xi_\infty\le s$. All sums below are over
$e\notin R(X)$. By \cref{prop:prob}(c),(d) for $p^i$,
$\sum_e\ip{p_e}{\xi_e}=\sum_{i\le d}k_i\sum_v\xi^i_v$. By
\cref{prop:prob}(e),
$\sum_e\ip{p_e}{\delta_e}\equiv\sum_{i\le d}k_i\sum_vu^i_v+O(n^{-10})$. So
the phase in \eqref{eq:fourier} cancels, and
\begin{equation}\label{eq:Iu}
 \cI(u+\xi)=e^{\ii\,O(n^{-10})}\exp\sum_eL_e(\delta_e+\xi_e).
\end{equation}
Since $L_e(0)=0$, $\nabla L_e(0)=0$ and $\nabla^3L_e$ is Lipschitz, Taylor's formula for
$L_e(\delta+\cdot)-L_e(\cdot)$ gives
\[
 L_e(\delta+\xi)=L_e(\xi)+L_e(\delta)+\ip{\nabla L_e(\delta)}\xi
 +\tfrac12\big(\nabla^2L_e(\delta)-\nabla^2L_e(0)\big)(\xi,\xi)
 +O(|\delta||\xi|^3).
\]
We sum over $e$ and use $\sum|\delta_e|^2\le T=\ell^4$ and
$|\xi_e|\le3s=3\ell^2n^{-1/2}$.
\begin{itemize}
\item By \eqref{eq:Le}, $\Imag L_e(\delta)=O(|\delta|^3)$. So
$\sum L_e(\delta_e)=-\Omega(u)+O(\ell^{-6}T)=-\Omega(u)+o(1)$.
\item By \eqref{eq:critical} the real part of
$\sum\ip{\nabla L_e(\delta_e)}{\xi_e}$ is $0$. The imaginary part is
$O(\sum|\delta_e|^2|\xi_e|)=O(Ts)=o(1)$.
\item $\nabla^2L_e(\delta)-\nabla^2L_e(0)=-\ii\tau_e(\delta,\cdot,\cdot)
+O(|\delta|^2)$, and $\sum|\delta_e|^2|\xi_e|^2=O(Ts^2)=o(1)$.
\item $\sum|\delta_e||\xi_e|^3\le\sqrt T(n^2(3s)^6)^{1/2}
=O(\ell^8n^{-1/2})=o(1)$.
\end{itemize}
Therefore
\begin{equation}\label{eq:expansion}
 \sum L_e(\delta_e+\xi_e)=-\Omega(u)+\sum L_e(\xi_e)-\tfrac\ii2P_2(\xi)+o(1),
 \qquad P_2(\xi)=\sum\tau_e(\delta_e,\xi_e,\xi_e).
\end{equation}

\emph{The mean of $P_2$ is $o(1)$.} We have
$\E P_2=\sum\tau_e(\delta_e,\sigma_{ee})$, where $\tau_e(t,\sigma_{ee})$ is the
contraction $\sum_{a,b}(\sigma_{ee})_{ab}\tau_e(t,\epsilon_a,\epsilon_b)$. The cells
$e\notin G$ are at most $n\ell^{31}$, and $|\sigma_{ee}|\le\frac Cn$. By the
Cauchy--Schwarz inequality their part is at most
$\frac Cn(n\ell^{31}T)^{1/2}=o(1)$. Let $\tau_0$ be the
tensor $\tau_e$ for $p_e=(\kappa_1,\dots,\kappa_d)$, and let
$\chi_0(t)=\varsigma_n\tau_0(t,\bv_0^{-1})$. This is a linear form on $\R^d$,
independent of $e$, with $|\chi_0|\le\frac Cn$. By \eqref{eq:prange} and
\cref{lem:typical},
\[
 \tau_e(t,\sigma_{ee})=\chi_0(t)+O\Big(\frac\zeta n|t|\Big)\qquad(e\in G).
\]
The error contributes at most
$\frac{C\zeta}n\sum|\delta_e|\le\frac{C\zeta}n\cdot n\sqrt T=C\ell^{-1}$. So
\[
 \E P_2=\chi_0\Big(\sum_{e\in G}\delta_e\Big)+o(1).
\]
To bound this sum, add \eqref{eq:critical} over all $v$. Each cell is counted
three times, so $\sum\nabla\omega_e(\delta_e)=0$. Since $\omega_e$ is even,
$\nabla\omega_e(\delta)=\bv_e\delta+O(|\delta|^3)$. Hence
\[
 \bv_0\sum_{e\in G}\delta_e
 =\sum_{e\in G}(\bv_0-\bv_e)\delta_e-\sum_{e\notin G}\bv_e\delta_e+O(1)
 =O\big(\zeta n\sqrt T+(n\ell^{31}T)^{1/2}+1\big).
\]
We multiply by $|\chi_0|\,|\bv_0^{-1}|=O(\frac1n)$ and get
$\E P_2=O(\zeta\sqrt T)+o(1)=O(\ell^{-1})+o(1)=o(1)$.

\emph{Integration.} By \cref{lem:gauss}(b), $\Var P_2\le\frac CnT\le\ell^5/n$. By
\cref{lem:gauss}(d), $|P_2|=o(1)$ outside an event $\mathcal X$ of
probability at most $e^{-n^{0.1}}$. Let
\[
 \mathcal J=\int_{\xi\in\cH^d,\ \norm\xi_\infty\le s}
 \exp\Big(\sum L_e(\xi_e)\Big)d\xi .
\]
If $\norm\xi_\infty\le s$, then $|\exp\sum L_e(\xi_e)|=e^{-\Omega(\xi)}\le
e^{-Q(\xi)/2+C\sum|\xi_e|^4}$, by \cref{lem:box} for the class of $0$. By
\cref{lem:gauss}(e), the $L^1$ norm of this function on the box is at most $CZ$. So
the points outside $\mathcal X$ contribute the claimed value up to an error
$o(Z)e^{-\Omega(u)}$. For $\xi\in\mathcal X$ in the box,
\cref{lem:box} gives
$|\cI(u+\xi)|\le e^{-\Omega(u+\xi)}\le e^{-\Omega(u)-Q(\xi)/2+C\ell^8}$, and
the same bound holds for $e^{-\Omega(u)}|\exp\sum L_e(\xi_e)|$. The contribution of
$\mathcal X$ is at most $e^{-\Omega(u)}Ze^{C\ell^8-n^{0.1}}$. This proves the
formula.

\emph{The real part of $\mathcal J$.} By \eqref{eq:Le}, on the box
\[
 \sum L_e(\xi_e)=-\tfrac12Q(\xi)-\tfrac\ii6P_3(\xi)+P_4(\xi)+O(n^2s^5),
\]
with $P_3$ and $P_4$ as in \cref{lem:gauss}, and $n^2s^5=o(1)$. By
\cref{lem:gauss}(c),(d), $P_4=\E P_4+o(1)$ outside an event of probability
$e^{-n^{0.1}}$, on which the integrand is at most
$e^{-Q/2+C\ell^8}$. With \cref{lem:gauss}(a),(e),(f) we get
\[
 \mathcal J=Ze^{\E P_4}\big(\E e^{-\ii P_3/6}+o(1)\big)
 =Ze^{\E P_4}\big(e^{-\Var(P_3)/72}+o(1)\big).
\]
Since $\E P_4$ and $\Var P_3$ are bounded, $\Real\mathcal J\ge cZ$.
\end{proof}

\section{Proof of \texorpdfstring{\cref{thm:partition}}{Theorem 1.3}}\label{sec:end}

\subsection{Existence}
We show that $\Real\int\cI\,d\mu\ge cZ$. Consider a class $\cC$ with its point
$u$ and box $\cB_u$. If $\theta\in\cB_u\cap\Theta$, then
$\operatorname{dist}_\Gamma(\theta,u)^2\le3ns^2=3\ell^4$, and
$\operatorname{dist}_\Gamma(u,\theta_*)^2\le C\ell$. So the components of $\theta$ are not
far from those of $\theta_*$. By \cref{lem:closefar} they are close, and
$\theta\in\cC$. Thus $\cB_u\cap\Theta\subset\cC$. It follows that
\[
 \int_{\cC}\cI\,d\mu=\int_{\cB_u}\cI\,d\mu
 -\int_{\cB_u\setminus\Theta}\cI\,d\mu
 +\int_{\cC\setminus\cB_u}\cI\,d\mu .
\]
By \eqref{eq:outside} the second term is at most $e^{-n\ell}Z$ in absolute
value.

\emph{Classes with $E_X(u)\le T$.} Here $Y=\varnothing$, since
$T<\eps_2n$. By \cref{prop:low} the first term has nonnegative
real part, and for the class of $0$, where $u=0$, its real part is at least
$cZ$. By \cref{prop:upper}(i) the third term is at most $e^{-c\ell^4}Z$.

\emph{Classes with $E_X(u)>T$ and $Y=\varnothing$.} By \cref{lem:box} and
\eqref{eq:Omega}, the first term is at most
$CZe^{-cT}=CZe^{-c\ell^4}$. The third term is at most $e^{-c\ell^4}Z$.

\emph{Classes with $Y\ne\varnothing$.} By \cref{prop:upper}(ii), the
left side is at most $e^{-cn}Z$.

There are at most $e^{C\ell^2}$ classes, and the part outside $\Theta$ is
bounded in \eqref{eq:outside}. So
\[
 \Real\int\cI\,d\mu\ge cZ-e^{C\ell^2}\big(Ce^{-c\ell^4}+e^{-cn}
 +e^{-n\ell}\big)Z-e^{-n\ell}Z\ge\frac c2Z .
\]
By \eqref{eq:fourier} and \cref{lem:quotient}(i),
\begin{equation}\label{eq:Plower}
 \mathsf P\ge(2\pi)^{-d|V|}\cdot\frac c2Z\ge e^{-Cn\ell}>0 .
\end{equation}
Hence the required partition exists.

\subsection{Counting}
Let $N=|\cS|$ and $H=\Ent(\kappa_1,\dots,\kappa_m)$. Consider a partition of $\cS$ into
a $k_1$-plex $S_1$, \dots, and a $k_m$-plex $S_m$, that occurs with positive
probability in the random colouring. Then all cells of $R(X)$ have colour
$m$, and their probabilities are $1$. By \eqref{eq:prange} the
logarithm of the probability of this partition is
\[
 \sum_{i=1}^m\sum_{e\in S_i}\log p^i_e
 =\sum_{i=1}^m|S_i|\log\kappa_i+O(\zeta n^2)+O(n\ell^{31}).
\]
The last error comes from the cells $e\notin G$. Since
$|S_i|=k_i|V|/3=\kappa_iN$, this is $-HN+O(\zeta n^2)$. The probabilities of all
these partitions add up to $\mathsf P$. By \eqref{eq:Plower} their number is at least
\[
 e^{-Cn\ell}\,e^{HN-C\zeta n^2}=e^{(H+o(1))N} .
\]
For the upper bound, the number of ordered partitions of $\cS$ into sets
of sizes $\kappa_1N,\dots,\kappa_mN$ is the multinomial coefficient
$N!/\prod_i(\kappa_iN)!\le e^{HN}$. This completes the proof of
\cref{thm:partition}.\qed

\medskip

More precisely, if $A$ denotes the number of ordered partitions, the
two estimates give
\begin{equation}\label{eq:rate}
 \exp\!\left(HN-\frac{Cn^2}{(\log n)^3}\right)
 \le A\le \exp(HN),
\end{equation}
where $C$ depends only on $\alpha$ and $m$. By the two-colour
reduction, \eqref{eq:rate} also holds for the number of individual
$k$-plexes in \cref{thm:one}, with $H=\Ent(\kappa,1-\kappa)$ and a
constant depending only on $\alpha$.

\section{Questions}\label{sec:questions}

\begin{enumerate}
\item \emph{Small $k$.} For which functions $k=k(n)=o(n)$ do the
conclusions of \cref{thm:one} hold? Our estimates hold for fixed
$\alpha>0$. As $\alpha$ decreases, we have no uniform positive lower
bound for the factor $e^{-\Var(P_3)/72}$ in the main term. Extending
the proof would require comparing this factor with the errors in
the same regime. We have no such comparison for $k=n^{1-c}$ with
$0<c<1$, or for fixed $k$, such as $k=2$ in Latin squares (Rodney's conjecture) or
$k=3$ in Steiner triple systems.

\item \emph{Partitions without a large part.} Is the condition
\eqref{eq:largepart} necessary in \cref{thm:partition}? In our proof the
cells of $R(X)$ all receive the colour of the largest part, and this raises the
probabilities of the other colours on certain other cells, up to
$\frac32\kappa_i+O(\zeta)$. This is where the condition is used. For example, can every large Latin square of
order $4n$ be partitioned into four $n$-plexes with $n$ even?

\item \emph{Even order and odd $k$.} Let $n$ be even. Which Latin squares of
order $n$ have a $k$-plex for some odd $k$? The abstracts of
Xu~\cite{Xu} and Ivers~\cite{Ivers} report criteria for the existence
of signed integral weights with odd line sums, answering a question
of Pula. Such a weight need not have entries in $\{0,1\}$.
Even an odd plex does not force all odd degrees in the middle range.
Indeed, some squares of
Egan and Wanless~\cite{EW} have $k$-plexes for odd $k$ just above $n/4$, but none for
odd $k<\lfloor n/4\rfloor$. Which sets of odd $k$ can occur?

\item \emph{Explicit bounds.} Find an explicit value of $n_0(\alpha)$.

\item \emph{Other hypergraphs.} The identity \eqref{eq:weight} requires that the
number of cells joining $v$ to $f$ does not depend on $v\notin f$. Which dense
regular linear $3$-uniform hypergraphs have proper regular spanning
subhypergraphs?
\end{enumerate}

\leansection
\section*{Use of artificial intelligence}

The author directed the project. Claude Opus 5.6 (Anthropic) found the
proof of the main theorems, wrote the first draft and checked references.
Separate sessions of that model reviewed the mathematics. Astra 6.3, used
through Codex, supplied the application to zero-sum flows, developed the
finite argument of the formal proof, wrote the Lean proofs, revised the
manuscript and checked references. Separate sessions reviewed the arguments
and the text and audited the formal statements. No human expert has reviewed the proofs.

\end{document}